\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,graphicx}
\usepackage[margin=28mm,top=26mm,bottom=26mm,headheight=23pt,headsep=9mm]{geometry}
\usepackage{xcolor,tikz,fancyhdr}
\definecolor{ink}{HTML}{152E44}
\definecolor{sea}{HTML}{006F72}
\definecolor{rust}{HTML}{B34C26}
\definecolor{slate}{HTML}{465C6B}
\definecolor{hair}{HTML}{CCD9DF}
\usepackage[unicode,colorlinks=true,allcolors=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Transverse decay in ellipsoidal billiards and the Green function of two intervals},
 pdfauthor={Mingli Yuan},pdfsubject={A ray through the focal hyperbola of a triaxial ellipsoid},
 pdfkeywords={MSC 2020 37C83, 37J35, ellipsoidal billiards, focal hyperbola, Green function, Pell equation, ray trapping, Hausdorff dimension}}
\renewcommand{\headrulewidth}{0.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{hair}\leaders\hrule height \headrulewidth\hfill}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\M}{\mathcal M}
\newcommand{\Sg}{\mathcal S}
\newcommand{\HH}{\mathcal H}
\newcommand{\gb}{G_B}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\T}{^{\mathsf T}}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\arctanh}{artanh}
\DeclareMathOperator{\PV}{PV}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Transverse decay in ellipsoidal billiards\\[3pt]
and the Green function of two intervals\par}
\vspace{10pt}
{\large Mingli Yuan}\par
\vspace{3pt}
{\small\href{https://orcid.org/0000-0002-6202-5671}{ORCID 0000-0002-6202-5671}
\quad\textcolor{hair}{\textbar}\quad 23 December 2026}
\end{center}
\medskip
\noindent\textbf{\color{ink}Abstract.}
A ray through a vertex of the focal hyperbola of a triaxial ellipsoid
approaches the plane of the longest and shortest axes when its middle-
and short-axis velocity components are nonzero. We prove two-sided
exponential bounds for the sum of two consecutive absolute heights,
in both time directions and through umbilic impacts. The rate per
impact equals the Green function of two intervals evaluated in the
gap. A strict derivative bound makes the absolute short-axis velocity
recoverable for a known table. The same rate governs normal growth
at every phase of the limiting planar level and the splitting of two
nearby billiard frequencies. For any open aperture the captured set has
Hausdorff dimension at most three, and at each fixed entry point
the bound is one. Both bounds are attained with arbitrarily small
openings. At an umbilic the captured directions form exactly one
circle for every sufficiently small opening containing that point.

\medskip
\noindent{\small\textbf{MSC 2020}\enspace Primary 37C83, secondary 37J35.\par}
\noindent{\small\textbf{Keywords}\enspace Ellipsoidal billiards, focal hyperbola,
transverse stability, Green function, ray trapping.\par}

\section{Which coordinate disappears?}\label{sec:problem}
In a numerical experiment on an ellipsoid with semiaxes \(5,3,2\), a ray
was aimed at \(P=(4,0,0)\) from a nearby random point. After fifteen
reflections the path appeared to flatten. The original question
\cite{mountain} asked whether one could use the effect to trap incoming
light in a genuinely three-dimensional trajectory. The proposed limiting
plane was the one containing the two longest axes. The projections in
Figure~\ref{fig:path} suggest a different answer.

\par\medskip\noindent
\begin{minipage}{\linewidth}
\centering\begin{tikzpicture}[x=0.626cm,y=0.626cm,line cap=round,line join=round,font=\footnotesize]
\begin{scope}[shift={(0.0,0)}]
\draw[hair] (-5.18,0)--(5.22,0) node[right,ink] {\(x\)};
\draw[hair] (0,-3.1)--(0,3.15) node[above,ink] {\(y\)};
\draw[slate,semithick] (0,0) ellipse [x radius=5,y radius=3];
\draw[rust,line width=0.78pt] (4.000000,0.000000) --
(4.309016,0.618032) --
(0.782071,1.140301) --
(-4.307833,0.032246) --
(-4.027423,-0.430230) --
(2.250241,-0.261678);
\fill[rust] (4.000000,0.000000) circle[radius=1.05pt];
\fill[rust] (4.309016,0.618032) circle[radius=1.05pt];
\fill[rust] (0.782071,1.140301) circle[radius=1.05pt];
\fill[rust] (-4.307833,0.032246) circle[radius=1.05pt];
\fill[rust] (-4.027423,-0.430230) circle[radius=1.05pt];
\fill[rust] (2.250241,-0.261678) circle[radius=1.05pt];
\draw[sea,line width=0.78pt] (0.882009,-0.007202) --
(4.565666,0.001095) --
(3.154692,0.003642) --
(-3.658718,0.000810) --
(-4.490793,-0.000945) --
(0.142493,-0.001130) --
(4.516154,0.000103) --
(3.535335,0.000494);
\fill[sea] (0.882009,-0.007202) circle[radius=1.05pt];
\fill[sea] (4.565666,0.001095) circle[radius=1.05pt];
\fill[sea] (3.154692,0.003642) circle[radius=1.05pt];
\fill[sea] (-3.658718,0.000810) circle[radius=1.05pt];
\fill[sea] (-4.490793,-0.000945) circle[radius=1.05pt];
\fill[sea] (0.142493,-0.001130) circle[radius=1.05pt];
\fill[sea] (4.516154,0.000103) circle[radius=1.05pt];
\fill[sea] (3.535335,0.000494) circle[radius=1.05pt];
\fill[ink] (4,0) circle[radius=1.4pt] node[below left,fill=white,inner sep=1pt,xshift=-1pt,yshift=-2pt] {\(P\)};
\end{scope}
\begin{scope}[shift={(11.9,0)}]
\draw[hair] (-5.18,0)--(5.22,0) node[right,ink] {\(x\)};
\draw[hair] (0,-2.1)--(0,2.15) node[above,ink] {\(z\)};
\draw[slate,semithick] (0,0) ellipse [x radius=5,y radius=2];
\draw[rust,line width=0.78pt] (4.000000,0.000000) --
(4.309016,0.927049) --
(0.782071,-1.823248) --
(-4.307833,1.015061) --
(-4.027423,-1.150005) --
(2.250241,1.777468);
\fill[rust] (4.000000,0.000000) circle[radius=1.05pt];
\fill[rust] (4.309016,0.927049) circle[radius=1.05pt];
\fill[rust] (0.782071,-1.823248) circle[radius=1.05pt];
\fill[rust] (-4.307833,1.015061) circle[radius=1.05pt];
\fill[rust] (-4.027423,-1.150005) circle[radius=1.05pt];
\fill[rust] (2.250241,1.777468) circle[radius=1.05pt];
\draw[sea,line width=0.78pt] (0.882009,1.968631) --
(4.565666,-0.815323) --
(3.154692,1.551664) --
(-3.658718,-1.363160) --
(-4.490793,0.879343) --
(0.142493,-1.999188) --
(4.516154,0.858310) --
(3.535335,-1.414293);
\fill[sea] (0.882009,1.968631) circle[radius=1.05pt];
\fill[sea] (4.565666,-0.815323) circle[radius=1.05pt];
\fill[sea] (3.154692,1.551664) circle[radius=1.05pt];
\fill[sea] (-3.658718,-1.363160) circle[radius=1.05pt];
\fill[sea] (-4.490793,0.879343) circle[radius=1.05pt];
\fill[sea] (0.142493,-1.999188) circle[radius=1.05pt];
\fill[sea] (4.516154,0.858310) circle[radius=1.05pt];
\fill[sea] (3.535335,-1.414293) circle[radius=1.05pt];
\fill[ink] (4,0) circle[radius=1.4pt] node[below left,fill=white,inner sep=1pt,xshift=-1pt,yshift=-2pt] {\(P\)};
\end{scope}
\end{tikzpicture}
\par\smallskip
\refstepcounter{figure}\label{fig:path}
\small\raggedright\textbf{\color{sea}Figure \thefigure.}\enspace The same ray seen in two projections.
The line through \(P\) has direction \((1,2,3)/\sqrt{14}\).
Orange traces the path from \(P\) through impact 5. Teal traces impacts
15 through 22. Each outline is the orthogonal projection of the ellipsoid.
\end{minipage}\par\medskip

\noindent The short-axis coordinate \(z\) keeps changing sign. The middle coordinate
\(y\) tends to zero, but it can pass close to zero long before the path
has flattened. A second height reveals how fast the ray is leaving the
plane at such a crossing. Together the two heights give a sharp decay law.

For a limiting polygon of least period \(2m\), half the trace of the
\(m\)-step normal matrix gives a Pell polynomial. Open arcs measure
the same exponent even at irrational levels.

\clearpage
\subsection{The launch experiment}
Write the reflecting surface and the focal hyperbola as
\begin{equation}\label{eq:geom}
 E=\left\{q=(x,y,z)\in\R^3:\ \frac{x^2}A+\frac{y^2}B+\frac{z^2}C=1\right\},
 \qquad
 \HH=\left\{y=0,\ \frac{x^2}{A-B}-\frac{z^2}{B-C}=1\right\},
\end{equation}
where \(A>B>C>0\) are the \emph{squared} semiaxes. The point
\(P=(\sqrt{A-B},0,0)\) is both a focus of the \(xy\) section and a vertex
of \(\HH\). Take a unit vector \(v^0\) on the oriented line through \(P\).
Label its first forward impact \(q_1\) and its preceding impact \(q_0\).
At every impact \(q_j\) write \(v_j\) for the inward velocity after specular
reflection, so \(v_0=v^0\). Extend the orbit in both directions in the
closed table. Define
\begin{equation}\label{eq:rho}
 \rho_j=\left(y_j^2/B+v_{j,y}^2\right)^{1/2},\qquad
 R_j=(|y_j|+|y_{j+1}|)/\sqrt B .
\end{equation}
We write \(a_j\asymp b_j\) when their ratio stays between two positive
constants. The time variable in every rate below counts impacts.

\begin{theorem}[Decay and recovery]\label{th:launch}
Suppose \(v_y^0 v_z^0\ne0\) and set
\[
 h=C+(B-C)(v_z^0)^2 .
\]
No tail of the orbit lies in an affine plane. Every chord crosses \(z=0\),
with \(\inf_j |z_{j+1}-z_j|>0\). For this orbit,
\begin{equation}\label{eq:main}
 R_j\asymp \rho_j\asymp \exp(-\lambda(h)|j|),\qquad j\in\mathbb Z .
\end{equation}
Let \(g_{K_h}\) be the Green function with pole at infinity for the
complement of \(K_h=[0,1/A]\cup[1/h,1/C]\). The rate
\(\lambda(h)=g_{K_h}(1/B)\) is a strictly decreasing real analytic
bijection
\[
 \lambda:(C,B)\longrightarrow
 \left(0,2\arctanh\sqrt{(A-B)/A}\right).
\]
In particular, if \(L=\lim_{j\to+\infty}-j^{-1}\log R_j\), then
\begin{equation}\label{eq:inverse}
 |v_z^0|=\sqrt{\frac{\lambda^{-1}(L)-C}{B-C}} .
\end{equation}
\end{theorem}

The constants in \eqref{eq:main} may depend on the launch. Affine
interpolation between the endpoints gives convergence of the entire
broken line to \(y=0\). The scalar \(L\) cannot distinguish the sign of
\(v_z^0\) or the remaining azimuth. If \(v_y^0=0\) the ray starts in the
limiting section. If \(v_z^0=0\) it stays in the \(xy\) ellipse and follows
the familiar focal trajectory, including the axial diameter as a special
case. Neither boundary case is needed for the theorem.

\subsection{The distinction between a ray and a beam}
A strictly convex intact mirror reflects an exterior ray back into the
exterior supporting half-space. We therefore remove a relatively open
patch of \(E\). A ray is \emph{captured} when it enters through the opening
and all later impacts avoid it. Theorem~\ref{th:hole} realizes a three-dimensional family
with rates near any prescribed interior value in an arbitrarily small opening.
Theorem~\ref{th:generic} places the opening on the original launch
line for almost every direction, allowing it to vary with the line.
Theorem~\ref{th:dimension} bounds the full trapped set for a fixed
opening and classifies the directions at an umbilic.

\smallskip
\noindent\textbf{Route through the proof.}
Sections~\ref{sec:integrals}--\ref{sec:sharp} match two singular
integrals and compare them with the heights. Section~\ref{sec:inverse}
identifies and inverts the rate. Sections~\ref{sec:planar}
and~\ref{sec:legendre} recover it from the limiting plane.
Section~\ref{sec:hole} uses the auxiliary ellipse in Appendix~\ref{app:fed}
to treat the exceptional entries. Appendix~\ref{app:freq} gives a
second measurement from regular caustics.

\clearpage
\section{Integrals and the singular levels}\label{sec:integrals}
The first integrals used here are classical. Delshams, Fedorov and
Ram\'irez-Ros \cite[\S5.1]{dfr} give them in the study of homoclinic
orbits. Their Proposition~5.1 treats the longest diameter, where two
integrals vanish. Our decay theorem assumes a positive short-axis integral.
Set \((D_1,D_2,D_3)=(C,B,A)\) in Fedorov \cite{fed}.
His Eq.~(5.5) supplies the Abelian differentials behind our translation.
His explicit asymptotic billiard solution
\cite[pp.~292--296, Eqs.~(6.7)--(6.15)]{fed} has two double roots,
at \(C,B\). Here only \(B\) is double and the other caustic is
\(h\in(C,B)\). His separate note \cite[\S1]{fednote} treats a
double root at \(C\) with the other caustic above \(B\).
The qualitative alternative of approach to a coordinate
hyperplane or confinement to it for a degenerate caustic is stated
in \cite[proof of Theorem~3.1]{drqual}.

For the topology and frequencies see \cite[\S5]{dr}, \cite{bel,cr}.
Veselov \cite[Theorem~8]{ves88} already gives the difference
operator and spectral curve for billiards. The planar Pell criterion
\cite[Theorem~3.1(a)]{pell}, the Green function of several intervals
\cite{multi} and the periodic discriminant formalism \cite{dks} are
also available. Here we connect these descriptions to the size of
two successive heights on a singular spatial orbit. In particular,
we control the comparison at the crossings where one height vanishes.
Section~\ref{sec:legendre} derives the normal growth law without a
periodicity or generic-phase hypothesis.

\subsection{A rational identity}
Let \(\M=\{(q,v):q\in E,\ |v|=1,\ N\cdot v<0\}\) be the collision space
with billiard map \(T\). Put \(a=(A,B,C)\),
\(D_t=\operatorname{diag}((a_i-t)^{-1})\), \(N=D_0q\), and
\(Q_t=q\T D_tq-1\). Define
\begin{equation}\label{eq:integrals}
 I_i=v_i^2+\sum_{k\ne i}\frac{(q_i v_k-q_k v_i)^2}{a_i-a_k},
 \qquad \sum_i I_i=1,\qquad i\in\{x,y,z\}.
\end{equation}
These functions are constant along each line. Expansion in partial
fractions gives
\begin{equation}\label{eq:disc}
 (q\T D_t v)^2-Q_t(v\T D_t v)=\sum_i\frac{I_i}{a_i-t}.
\end{equation}
At a reflection \(v'=v-2(N\cdot v)N/|N|^2\), use
\[
 q\T D_t N=Q_t/t,\qquad
 v\T D_t N=(q\T D_t v-N\cdot v)/t,\qquad
 N\T D_t N=(Q_t/t-|N|^2)/t .
\]
Substitution leaves the left side of \eqref{eq:disc} unchanged. Comparing
poles proves invariance of \eqref{eq:integrals}.

\subsection{The family under consideration}
Let \(\M_0=\{(q,v)\in\M:y=v_y=0\}\), the invariant planar billiard.
For the decay estimate we work on
\begin{equation}\label{eq:sector}
 \Sg=\{(q,v)\in\M\setminus\M_0:I_y=0,\quad C<h<B,\quad
 h=C+(A-C)I_z\}.
\end{equation}
At \(P\), direct evaluation gives \(I_y=0\) and
\(I_z=(B-C)(v_z^0)^2/(A-C)\). Hence all launches of
Theorem~\ref{th:launch} belong to \(\Sg\). The right side of
\eqref{eq:disc} on this family reduces to
\begin{equation}\label{eq:reduced}
 \frac{h-t}{(A-t)(C-t)} .
\end{equation}

\begin{lemma}[Transverse measurements]\label{lem:trans}
On \(\Sg\) the length \(\ell_j\) of each chord and its vertical displacement
satisfy
\begin{equation}\label{eq:length}
 J=|N\cdot v|=\sqrt{h/(AC)},\quad
 \ell_j=\frac{2J}{v_j\T D_0v_j}\ge 2CJ,\quad
 |z_{j+1}-z_j|\ge 2CJ\sqrt{I_z}.
\end{equation}
Also \(R_j\asymp\rho_j\) uniformly on \(\Sg\), and no infinite tail
lies in an affine plane.
\end{lemma}
\begin{proof}
Set \(t=0\) in \eqref{eq:disc} at an impact and solve
\(Q_0(q_j+\ell v_j)=0\) for the nonzero root. Since the denominators
in \(I_z-v_z^2\) are negative, \(v_z^2\ge I_z>0\). This proves
\eqref{eq:length}. Now \(y_{j+1}=y_j+\ell_j v_{j,y}\), with
\(2C/\sqrt A\le\ell_j\le2\sqrt A\). These bounds give both comparisons
in \eqref{eq:rho} by the triangle inequality.

If a tail lies in an affine plane with direction space \(V\), every
velocity jump on its interior belongs to \(V\). These nonzero jumps
are parallel to \(D_0q_j\), so the points also lie in \(D_0^{-1}V\).
A collinear tail would retrace a normal chord at both endpoints.
Their normals are parallel, so the endpoints are antipodal and the
chord is an axis. This is impossible by \(I_x,I_z>0\). Thus three
noncollinear points force the affine plane to equal \(D_0^{-1}V\).
The three distinct eigenvalues force \(V\) to be a coordinate plane.
The \(xy\) and \(yz\) planes contradict \(I_z,I_x>0\), respectively.
The \(xz\) plane is excluded by reversibility and \eqref{eq:sector}.
\end{proof}

\section{Separation and the focal hyperbola}\label{sec:sep}
Let \(r,u,w\) be the ordered roots in \(t\) of the monic cubic
\[
 (A-t)(B-t)(C-t)Q_t=(t-r)(t-u)(t-w).
\]
At points with \(xyz\ne0\), monotonicity of \(Q_t\) between its poles
and \(Q_0\le0\) give interlacing. At a root, \eqref{eq:reduced} is a
square by \eqref{eq:disc}. This excludes \(C<u<h\). Evaluation of
the cubic at \(B\) gives
\begin{equation}\label{eq:roots}
 0\le r\le C<h\le u\le B\le w\le A,\qquad
 y^2=\frac{(B-r)(B-u)(w-B)}{(A-B)(B-C)} .
\end{equation}
No flight lies in a coordinate plane, by the same invariants and
reversibility. Thus continuity along each flight gives
\eqref{eq:roots} everywhere. If \(y=0\), then \(v_y\ne0\), and
\(I_y=0\) implies \(q\in\HH\). At such a point \(B\) is a double
root, since the remaining factor after cancellation of \(B-t\)
also vanishes at \(B\). In particular \(u=w=B\). Similarly \(z=0\)
implies \(r=C\) and \(x=0\) implies \(w=A\).

Put
\begin{equation}\label{eq:G}
 G(t)=\sqrt{(A-t)(t-C)(t-h)},\qquad \gb=G(B),
\end{equation}
taking the positive root on \((-\infty,C)\) and \((h,A)\). Dots denote
unit-speed flight derivatives. At simple roots away from poles we have
\(\dot t=-2q\T D_t v/(q\T D_t^2q)\). Using the derivative of the cubic
and \eqref{eq:reduced} yields, for \(\{t,t',t''\}=\{r,u,w\}\),
\begin{equation}\label{eq:speed}
 |\dot t|=\frac{2|B-t|G(t)}{|t-t'|\,|t-t''|}.
\end{equation}

\begin{lemma}[One radial excursion]\label{lem:radial}
Every flight takes \(r\) from \(0\) to \(C\) and back to \(0\), strictly
monotonically on the two legs. At reflection the derivatives of the
simple roots \(u,w\) agree on the two sides.
\end{lemma}
\begin{proof}
The root \(r\) is simple everywhere, positive inside and zero at the
ends. By \eqref{eq:speed} its interior maximum must be \(C\), since
\(r\) stays separated from \(u,w\). The formula for \(|\dot r|\)
extends by continuity across their collision. The value \(C\) requires
\(z=0\) by evaluation of the cubic at \(C\), and \(v_z\ne0\) gives
exactly one such crossing.

At the boundary a simple root \(t=u,w\) away from the poles has gradient
proportional to \(D_t q\), orthogonal to \(N\) by \(q\T D_tN=Q_t/t\).
Reflection preserves its derivative. At a simple root \(w=A\) this
follows by continuity, or from the smooth local maximum of \(w\).
\end{proof}

The events \(z=0,x=0,y=0\) are isolated on each chord. The same holds
for \(u=h\). Otherwise \(Q_h\) would vanish on a whole line. Then
\(Q_h=q\T D_h v=v\T D_h v=0\), forcing at least a double zero of
\eqref{eq:disc} at \(h\), contrary to \eqref{eq:reduced}.
These facts permit integration on finitely many smooth subintervals
of each chord.

\subsection{Matching the two logarithms}\label{sec:pv}
Set \(f(t)=1/(B-t)\) and write
\begin{equation}\label{eq:K}
 K=\frac{\displaystyle\int_{-\infty}^C f(t)\dd t/G(t)}
         {\displaystyle\int_{-\infty}^C\dd t/G(t)}
  =\frac{\displaystyle\PV\int_h^A f(t)\dd t/G(t)}
         {\displaystyle\int_h^A\dd t/G(t)},\qquad
 g(t)=\frac{f(t)-K}{G(t)} .
\end{equation}
For the second equality take
\(S(\zeta)=\sqrt{A-\zeta}\sqrt{\zeta-C}\sqrt{\zeta-h}\) in the upper
half-plane, with each root principal. Its upper boundary values are
\(G\) on \((h,A)\), \(-G\) on \((-\infty,C)\), and purely imaginary
on the other two intervals. Integrate \(1/S\) and \(f/S\) over upper
half-disks, indenting the real singularities. The large arcs give
\(O(R^{-1/2})\) or less. Arcs about square-root singularities give
\(O(\sqrt\epsilon)\), and the symmetric indentation about \(B\) has
purely imaginary limiting contribution. Taking real parts gives
equality of the two numerators and of the two denominators.

Define the oriented integral at ordinary points by
\begin{equation}\label{eq:W}
 U(u)=\int_h^u g(t)\dd t,\qquad V(w)=\int_A^w g(t)\dd t,\qquad
 W=\sigma_u U(u)+\sigma_w V(w),\quad
 \sigma_t=\sgn(\dot t).
\end{equation}
At \(u=h\) or \(w=A\) the corresponding primitive vanishes, so either
sign is allowed. Lemma~\ref{lem:radial} gives continuity at ordinary
impacts. The remaining issue is a simultaneous arrival at \(B\).

\begin{lemma}[Continuation through the focal hyperbola]\label{lem:cross}
The expression \(W\) has equal finite limits on the two sides of every
crossing of \(\HH\), including one at a reflection.
\end{lemma}
\begin{proof}
Let \(d=B-u,\ e=w-B\). As \(d,e\) tend to zero, integration of the
simple pole gives
\begin{equation}\label{eq:regular}
 U(B-d)=-\frac{\log(d/B)}{\gb}+c+O(d),\quad
 V(B+e)=-\frac{\log(e/B)}{\gb}+c+O(e).
\end{equation}
The two constants agree since a common cutoff in \(t\) gives their
difference as
\(\PV\int_h^A g(t)\dd t=0\) by \eqref{eq:K}. Use signed flight time
\(\tau\) from the crossing. From the quadratic coefficient of the
cubic and \eqref{eq:roots},
\begin{align}
 e-d&= A+C-B-|q|^2-r=\alpha\tau+O(\tau^2),\label{eq:diff}\\
 de&=\beta\tau^2+O(|\tau|^3),\qquad
 \beta=\frac{(A-B)(B-C)v_y^2}{B-r}>0,\label{eq:prod}
\end{align}
where the last expression is evaluated at \(\tau=0\).
At a boundary crossing \(N_y=0\), so \(v_y\) is unchanged.
Also \(\nabla r=-2N/|N|^2\) at \(r=0\). Thus
\(\alpha=(-2q-\nabla r)\cdot v\) is unchanged, since
\((-2q-\nabla r)\cdot N=0\). Both expansions use the same coefficients
on the two sides.

Put \(D=\sqrt{\alpha^2+4\beta}\). Solving the two equations shows that
\((d,e)/|\tau|\) tends to \((D+\alpha,D-\alpha)/2\) from the left
and the reversed pair from the right. The expansions can be differentiated
on each side, since \(r\) is simple and the square root in the quadratic
formula is \(|\tau|\) times a positive one-sided analytic function.
Consequently \((\sigma_u,\sigma_w)\) changes from \((+,-)\) to
\((-,+)\). The reversal of the ratio cancels the reversal of signs in
\eqref{eq:regular}. The common value is
\begin{equation}\label{eq:cross}
 W=\frac{1}{\gb}\log\frac{D-\alpha}{D+\alpha}.
 \qedhere
\end{equation}
\end{proof}

\begin{proposition}[Translation per impact]\label{prop:drift}
With this continuation, \(W_j=W(q_j,v_j)\) satisfies
\begin{equation}\label{eq:rate}
 W_{j+1}-W_j=\Delta(h)=2\int_0^C \frac{f(t)-K}{G(t)}\dd t>0,
 \qquad \lambda(h)=\tfrac12\gb\Delta(h).
\end{equation}
\end{proposition}
\begin{proof}
At ordinary points \eqref{eq:speed} gives
\begin{align*}
 \dot W
 &=\frac{2}{w-u}\left(\frac{1-K(B-u)}{u-r}
                    +\frac{-1-K(w-B)}{w-r}\right)\\
 &=\frac{2[1-K(B-r)]}{(u-r)(w-r)}
 =\frac{f(r)-K}{G(r)}|\dot r|.
\end{align*}
The middle expression stays bounded since \(u-r,w-r\ge h-C\).
This holds even as \(u,w\to B\).
Lemmas~\ref{lem:radial} and~\ref{lem:cross} therefore give the asserted
increment. The weighted mean of \(f\) on \((0,C)\) with weight \(1/G\)
exceeds its mean on \((-\infty,C)\), since \(f\) is strictly increasing
there. This proves positivity.
\end{proof}

\section{Why two heights give the exact exponent}\label{sec:sharp}
A small height can arise from a crossing or from approach to the
invariant plane. The velocity distinguishes these two events.

\begin{theorem}[Uniform comparison]\label{th:sharp}
For \(h\) in any compact subinterval of \((C,B)\), uniformly on the
corresponding states in \(\Sg\),
\begin{equation}\label{eq:sharp}
 \rho^2=\frac{y^2}{B}+v_y^2\asymp \exp(-\gb|W|).
\end{equation}
Consequently \eqref{eq:main} holds on every orbit in \(\Sg\).
\end{theorem}
\begin{proof}
Work first at \(y\ne0\). We allow points on the adjoining flight with
\(0\le r\le C/2\), so we can pass to the limit at exceptional impacts.
Writing \(d=B-u,\ e=w-B\) as before, \eqref{eq:roots} and
\eqref{eq:speed} give
\begin{align}
 \frac{y^2}B&\asymp\frac{de}{B^2},\label{eq:ybound}\\
 \frac{2v_y}{y}
 &=-\frac{\dot r}{B-r}
 +\frac{2}{d+e}\left(\frac{\sigma_w G(w)}{w-r}
                    -\frac{\sigma_u G(u)}{u-r}\right).
 \label{eq:velocity}
\end{align}
The first term is bounded. The regularized primitives satisfy
\begin{equation}\label{eq:bounded}
 \gb U(u)=-\log(d/B)+O(1),\qquad
 \gb V(w)=-\log(e/B)+O(1)
\end{equation}
on their full intervals. Indeed, near \(B\) subtract the pole explicitly
as in \eqref{eq:regular}. Away from \(B\) the substitution
\(t=h+(A-h)\sin^2\theta\) removes the endpoint singularities. The
bounds are uniform because \(h\) stays in a compact subinterval.

\smallskip
\noindent\emph{Equal signs.}
When \(\sigma_u=\sigma_w\), the difference quotient in
\eqref{eq:velocity} is bounded. For \(d+e\) small this follows by
differentiating \(G(t)/(t-r)\) near \(B\), and otherwise the denominator
is bounded below. Hence
\[
 \rho^2\asymp de/B^2,\qquad
 \gb |W|=-\log(de/B^2)+O(1).
\]
Indeed \(de/B^2\) is bounded above, so the negative part of
\(-\log(de/B^2)\) is bounded.

\smallskip
\noindent\emph{Opposite signs.}
When \(\sigma_u=-\sigma_w\) and \(d+e\) is small, the two positive
magnitudes in parentheses in \eqref{eq:velocity} add. Their sum is
uniformly bounded below since \(\gb\) has a positive minimum on the
compact range of \(h\) and \(r\le C/2\). The term with \(1/(d+e)\) then dominates
the bounded radial term. It follows that
\begin{equation}\label{eq:opposite}
 \rho^2\asymp\frac{de}{(d+e)^2}
       \asymp\min\{d/e,e/d\},\qquad
 \gb|W|=|\log(e/d)|+O(1).
\end{equation}
For \(d+e\) bounded away from zero the first comparison follows from
\eqref{eq:ybound} and boundedness of the whole right side of
\eqref{eq:velocity}. The logarithmic estimate follows from
\eqref{eq:bounded} throughout.

Both cases give \eqref{eq:sharp}. At a turning point the sign chosen for
the vanishing term makes no difference. At a focal impact pass to the
one-sided limit along the outgoing flight by Lemma~\ref{lem:cross}.
Finally \(W_j=W_0+j\Delta\), so
\[
 \big|\,|W_j|-|j|\Delta\,\big|\le |W_0|.
\]
Taking square roots in \eqref{eq:sharp} proves the result by
Lemma~\ref{lem:trans} and \eqref{eq:rate}.
\end{proof}

In particular \(-\log R_j=\lambda(h)|j|+O(1)\) on every such orbit.
A single height can vanish. At an impact with \(y=0\), set
\(T_*=q-N/|N|^2\). Then
\[
 |N|^2=B/(AC),\quad |T_*|^2=(A-B)(B-C)/B,\qquad
 v_y^2=(1-h/B)\,\operatorname{sech}^2(\gb W/2).
\]
Indeed the first two identities follow from \(q\in E\cap\HH\).
In \eqref{eq:diff}--\eqref{eq:prod} we have
\(\alpha=-2T_*\cdot v\) and \(\beta=|T_*|^2v_y^2\).
The unit vectors along \(N,T_*\) and the middle axis are orthogonal.
Thus \(D^2=\alpha^2+4\beta=4|T_*|^2(1-h/B)\). The last identity follows
from \eqref{eq:cross} since \(\operatorname{sech}^2(\gb W/2)=4\beta/D^2\).

\section{The rate as an inverse measurement}\label{sec:inverse}
There is a positive integral representation of the rate which avoids
both signed integrals and principal values. Write
\[
 I=(-\infty,0),\qquad J_+=(0,C),\qquad
 m_h(t)=\frac1{G(t)},\qquad M=\int_{-\infty}^C m_h(t)\dd t .
\]
Define the positive quantity
\[
 \mathcal I(h)=\int_I\int_{J_+}
        (f(t)-f(s))m_h(s)m_h(t)\dd t\dd s.
\]
Expanding \(K\) in \eqref{eq:rate}, the part of the double integral on
\(J_+\times J_+\) cancels by antisymmetry. We obtain
\begin{equation}\label{eq:double}
 \lambda(h)=\gb\,\mathcal I(h)/M
           =\gb\int_{-\infty}^0 (K-f(s))m_h(s)\dd s .
\end{equation}

This is a real normalization of a third-kind integral. Removing the
double factor \((t-B)^2\) in the quintic of \cite[p.~283]{fed} gives
\(\nu^2=(A-t)(t-C)(t-h)\). On the sheet with \(\nu=G(t)\) for \(t<C\),
\eqref{eq:double} integrates
\(\gb\big((t-B)^{-1}+K\big)\dd t/\nu\) from \(-\infty\) to \(0\).
Its residues over \(B\) are \(1,-1\). Equation~\eqref{eq:K} fixes the
holomorphic term. See Appendix~\ref{app:fed} for the sheet convention.

\begin{theorem}[Strict monotonicity and endpoints]\label{th:mono}
The positive real analytic function \(\lambda\) satisfies
\begin{equation}\label{eq:slope}
 \frac{\lambda'(h)}{\lambda(h)}<-\frac{1}{2(B-h)},\qquad C<h<B .
\end{equation}
Its limits are
\begin{equation}\label{eq:ends}
 \lim_{h\downarrow C}\lambda(h)=2\arctanh\sqrt{\frac{A-B}A},
 \qquad
 \lim_{h\uparrow B}\frac{\lambda(h)}{\sqrt{B-h}}
 =\sqrt{(A-B)(B-C)}\,\frac{\mathcal I(B)}{M_B}>0,
\end{equation}
where \(M_B,\mathcal I(B)\) use \(h=B\) in the weight.
\end{theorem}
\begin{proof}
For \(h\) near any \(h_0>C\), expand the factor \((h-t)^{-1/2}\)
about \(h_0\). The resulting binomial series converges uniformly for
\(|h-h_0|\le (h_0-C)/2\) and \(t<C\). This proves analyticity of the
integrals by termwise integration. For the pair integral the product
of the two series is dominated by a constant times
\(m_{h_0}(s)m_{h_0}(t)\), since \(f\) is bounded on \(t<C\). Let \(\E_M\) denote expectation for
the mass \(m_h/M\), and \(\E_{\rm pair}\) expectation for the positive pair
density defining \(\mathcal I(h)\), normalized to mass one. With
\(\phi(t)=1/(h-t)\), logarithmic differentiation gives
\begin{equation}\label{eq:deriv}
 2(\log\lambda)'=-\frac1{B-h}
   -\E_{\rm pair}[\phi(s)+\phi(t)]+\E_M[\phi].
\end{equation}
Under the pair measure the marginal density on \(J_+\) is proportional
to \(m_h(t)b(t)\), where
\[
 b(t)=\int_I (f(t)-f(s))m_h(s)\dd s .
\]
Both \(b\) and \(\phi\) increase strictly. Thus the mean of \(\phi\)
under this marginal exceeds its mean under \(m_h\) restricted to
\(J_+\). Indeed, for independent samples \(T,T'\) from the latter
probability distribution, the product
\((b(T)-b(T'))(\phi(T)-\phi(T'))\) has positive mean, twice the
covariance. The conditional mean on \(J_+\) already exceeds
\(\E_M[\phi]\), since \(\phi\) increases on the entire interval.
Together with \(\phi(s)>0\) this proves \eqref{eq:slope}.

At \(h=B\) the mass and pair integrals have finite positive limits.
This gives the second limit in \eqref{eq:ends}. As \(h\downarrow C\)
the mass diverges logarithmically near \(C\), by comparison with
\(\int_0^\epsilon [x(x+h-C)]^{-1/2}\dd x\), while the mass
of \((-\infty,C-\epsilon)\) remains bounded for each fixed \(\epsilon>0\). Hence \(K\to f(C)\).
On \(I\) we can pass to the limit in \eqref{eq:double} by domination
with a constant times \(1/((C-s)\sqrt{A-s})\). Simplifying gives
\[
 \lim_{h\downarrow C}\lambda(h)
 =\sqrt{A-B}\int_{-\infty}^0\frac{\dd s}{(B-s)\sqrt{A-s}}
 =\log\frac{\sqrt A+\sqrt{A-B}}{\sqrt A-\sqrt{A-B}} ,
\]
where the last substitution is \(u=\sqrt{A-s}\).
\end{proof}

\subsection{The Green function of two intervals}\label{sec:green}
Write \(g_K\) for the Green function of the complement of a finite
union of nondegenerate real intervals \(K\), with pole at infinity.
Our normalization is \(g_K(\xi)=\log|\xi|+O(1)\) near infinity,
with continuous boundary value zero on \(K\).

\begin{theorem}[The value in the gap]\label{th:green}
Put \(K_h=[0,1/A]\cup[1/h,1/C]\). Then
\begin{equation}\label{eq:green}
 \boxed{\displaystyle\lambda(h)=g_{K_h}(1/B).}
\end{equation}
In particular, fixing the planar level fixes the two intervals.
Changing the middle semiaxis moves the evaluation point through the gap.
\end{theorem}
\begin{proof}
In the original variable take the slit domain
\(\Omega=\widehat{\mathbb C}\setminus([C,h]\cup[A,\infty])\),
where the second slit includes infinity. In the upper half-plane use
the branch \(S\) of Section~\ref{sec:pv} and set
\[
 U_B(z)=\gb\,\operatorname{Re}
       \int_C^z\frac{f(t)-K}{S(t)}\dd t.
\]
The lower limit is integrable. The differential is purely imaginary
on the slits and real elsewhere on the real line, except at its pole.
The boundary value of \(U_B\) on the first slit is zero. Its value
on the second is zero as well, by the principal value in
\eqref{eq:K}. The indentation at \(B\) contributes only an imaginary
constant. At each finite slit endpoint the primitive differs from its
limit by \(O(|z-z_0|^{1/2})\), and at infinity by \(O(|z|^{-1/2})\).

On the remaining real intervals the normal derivative of the real
part vanishes. Even reflection therefore gives a single harmonic
function on \(\Omega\setminus\{B\}\). The residue of the normalized
differential at \(B\) is \(-1\), so
\(U_B(z)=-\log|z-B|+O(1)\). The difference from
\(G_\Omega(\,\cdot\,,B)\) has a removable singularity at \(B\) and
zero boundary values. The maximum principle gives equality. Since \(S=-G\) on
\((-\infty,C)\), formula~\eqref{eq:rate} gives \(U_B(0)=\lambda(h)\).
Green function symmetry \cite[Proposition~10.8]{schlag} and inversion
\(\xi=1/z\) now give
\[
 U_B(0)=G_\Omega(0,B)=G_\Omega(B,0)=g_{K_h}(1/B).\qedhere
\]
\end{proof}

As \(h\) increases, \(K_h\) grows, so domain monotonicity also
gives monotonicity of the rate. Section~\ref{sec:example} gives an
independent real-variable check of \eqref{eq:green}.

\begin{proof}[Proof of Theorem~\ref{th:launch}]
Evaluation at \(P\) places the launch in \(\Sg\).
Lemmas~\ref{lem:trans} and~\ref{lem:radial} give the geometric assertions.
Theorems~\ref{th:sharp}, \ref{th:mono} and \ref{th:green} give the
estimate, the full range of the rate and its Green function expression,
hence \eqref{eq:inverse}.
\end{proof}

A finite observation window has a simple interpretation. For fixed
launch there is a constant \(c\) such that
\[
 \left|\frac{\log R_m-\log R_n}{n-m}-\lambda(h)\right|
 \le \frac{2c}{n-m}\qquad (0\le m<n).
\]
Indeed take \(c=\sup_{j\ge0}|\log R_j+j\lambda(h)|\).
This bound depends on the orbit and uses exact measurements.
It gives no noise tolerance once the heights fall below instrumental
resolution.

\subsection{Moving the middle semiaxis}\label{sec:gap}
Theorem~\ref{th:mono} fixes the table and varies the launch.
We can instead fix \(A,C,h\) and vary \(B\) in \((h,A)\).
Write \(\alpha=1/A,\ \beta=1/h,\ \gamma=1/C\) and
\[
 \mathcal D_h(t)=t(t-\alpha)(t-\beta)(t-\gamma),\qquad
 d=\frac{\int_\alpha^\beta t\,\dd t/\sqrt{\mathcal D_h(t)}}
         {\int_\alpha^\beta \dd t/\sqrt{\mathcal D_h(t)}} .
\]
The classical interval formula \cite[Theorem~4.2]{multi}
with positive real square roots in the gap gives
\begin{equation}\label{eq:gap}
 g_{K_h}(s)=\int_\alpha^s\frac{d-t}{\sqrt{\mathcal D_h(t)}}\dd t,
 \qquad \alpha<s<\beta .
\end{equation}
Indeed, off \(K_h\) take the branch of \(\sqrt{\mathcal D_h(z)}\)
asymptotic to \(z^2\), pairing the endpoints of each interval. This
branch is negative in the gap. The differential
\((z-d)\dd z/\sqrt{\mathcal D_h(z)}\) has imaginary periods, since
its boundary values along each slit are imaginary and small endpoint
arcs contribute zero in the limit. The real part of its integral
from \(\alpha\) vanishes on both slits by the choice of \(d\).
It grows as \(\log|z|+O(1)\) at infinity. This proves \eqref{eq:gap}
by uniqueness. Since
\(\alpha<d<\beta\) and \(s=1/B\) traverses this gap bijectively,
the largest rate occurs at \(B=1/d\), and each
strictly positive rate below it is attained for two values of \(B\).

\par\medskip\noindent
\begin{minipage}{\linewidth}
\centering\begin{tikzpicture}[x=12.6cm,y=2.57cm,font=\footnotesize,line cap=round,line join=round]
\draw[slate,thin] (-.01,0)--(1.04,0) node[above right,ink] {\(\xi\)};
\draw[hair] (0,0)--(0,1.02);
\draw[sea,line width=2.2pt] (0,0)--(.16,0) (.84,0)--(1,0);
\node[ink,below=3pt] at (0,0) {\(0\)};
\node[ink,below=3pt] at (.16,0) {\(1/A\)};
\node[ink,below=3pt] at (.84,0) {\(1/h_4\)};
\node[ink,below=3pt] at (1,0) {\(1/C\)};
\node[rust,below=3pt] at (.44444444,0) {\(1/B\)};
\node[rust,below=3pt] at (.55555556,0) {\(1/B^\prime\)};
\draw[rust,densely dashed,thin] (0,0.81994647)--(.55555556,.81994647)--(.55555556,0);
\draw[rust,densely dashed,thin] (.44444444,.81994647)--(.44444444,0);
\node[rust,above right=1.8pt] at (0,.81994647) {\(\lambda=0.819946\ldots\)};
\draw[ink,line width=0.95pt] (0.160000,0.000000) --
(0.160052,0.016185) --
(0.160207,0.032361) --
(0.160466,0.048519) --
(0.160828,0.064649) --
(0.161294,0.080743) --
(0.161863,0.096791) --
(0.162534,0.112786) --
(0.163309,0.128717) --
(0.164186,0.144577) --
(0.165165,0.160358) --
(0.166247,0.176050) --
(0.167430,0.191647) --
(0.168714,0.207141) --
(0.170099,0.222524) --
(0.171585,0.237788) --
(0.173171,0.252928) --
(0.174856,0.267936) --
(0.176641,0.282806) --
(0.178524,0.297531) --
(0.180505,0.312107) --
(0.182583,0.326526) --
(0.184757,0.340785) --
(0.187028,0.354878) --
(0.189395,0.368801) --
(0.191855,0.382548) --
(0.194410,0.396116) --
(0.197058,0.409501) --
(0.199798,0.422700) --
(0.202629,0.435708) --
(0.205551,0.448523) --
(0.208563,0.461141) --
(0.211664,0.473561) --
(0.214852,0.485780) --
(0.218127,0.497795) --
(0.221488,0.509604) --
(0.224934,0.521207) --
(0.228464,0.532600) --
(0.232076,0.543782) --
(0.235770,0.554753) --
(0.239545,0.565510) --
(0.243399,0.576054) --
(0.247331,0.586383) --
(0.251340,0.596496) --
(0.255424,0.606392) --
(0.259584,0.616072) --
(0.263816,0.625534) --
(0.268121,0.634779) --
(0.272496,0.643806) --
(0.276940,0.652615) --
(0.281452,0.661206) --
(0.286031,0.669579) --
(0.290675,0.677734) --
(0.295383,0.685671) --
(0.300153,0.693390) --
(0.304984,0.700891) --
(0.309874,0.708176) --
(0.314823,0.715243) --
(0.319827,0.722093) --
(0.324887,0.728727) --
(0.330000,0.735145) --
(0.335165,0.741347) --
(0.340380,0.747334) --
(0.345643,0.753107) --
(0.350954,0.758664) --
(0.356310,0.764008) --
(0.361710,0.769138) --
(0.367151,0.774054) --
(0.372634,0.778758) --
(0.378155,0.783249) --
(0.383713,0.787529) --
(0.389307,0.791597) --
(0.394934,0.795454) --
(0.400594,0.799099) --
(0.406283,0.802535) --
(0.412002,0.805760) --
(0.417747,0.808776) --
(0.423517,0.811582) --
(0.429310,0.814179) --
(0.435125,0.816567) --
(0.440960,0.818747) --
(0.446812,0.820718) --
(0.452681,0.822481) --
(0.458564,0.824037) --
(0.464460,0.825384) --
(0.470367,0.826524) --
(0.476283,0.827457) --
(0.482206,0.828182) --
(0.488134,0.828700) --
(0.494066,0.829010) --
(0.500000,0.829114) --
(0.505934,0.829010) --
(0.511866,0.828700) --
(0.517794,0.828182) --
(0.523717,0.827457) --
(0.529633,0.826524) --
(0.535540,0.825384) --
(0.541436,0.824037) --
(0.547319,0.822481) --
(0.553188,0.820718) --
(0.559040,0.818747) --
(0.564875,0.816567) --
(0.570690,0.814179) --
(0.576483,0.811582) --
(0.582253,0.808776) --
(0.587998,0.805760) --
(0.593717,0.802535) --
(0.599406,0.799099) --
(0.605066,0.795454) --
(0.610693,0.791597) --
(0.616287,0.787529) --
(0.621845,0.783249) --
(0.627366,0.778758) --
(0.632849,0.774054) --
(0.638290,0.769138) --
(0.643690,0.764008) --
(0.649046,0.758664) --
(0.654357,0.753107) --
(0.659620,0.747334) --
(0.664835,0.741347) --
(0.670000,0.735145) --
(0.675113,0.728727) --
(0.680173,0.722093) --
(0.685177,0.715243) --
(0.690126,0.708176) --
(0.695016,0.700891) --
(0.699847,0.693390) --
(0.704617,0.685671) --
(0.709325,0.677734) --
(0.713969,0.669579) --
(0.718548,0.661206) --
(0.723060,0.652615) --
(0.727504,0.643806) --
(0.731879,0.634779) --
(0.736184,0.625534) --
(0.740416,0.616072) --
(0.744576,0.606392) --
(0.748660,0.596496) --
(0.752669,0.586383) --
(0.756601,0.576054) --
(0.760455,0.565510) --
(0.764230,0.554753) --
(0.767924,0.543782) --
(0.771536,0.532600) --
(0.775066,0.521207) --
(0.778512,0.509604) --
(0.781873,0.497795) --
(0.785148,0.485780) --
(0.788336,0.473561) --
(0.791437,0.461141) --
(0.794449,0.448523) --
(0.797371,0.435708) --
(0.800202,0.422700) --
(0.802942,0.409501) --
(0.805590,0.396116) --
(0.808145,0.382548) --
(0.810605,0.368801) --
(0.812972,0.354878) --
(0.815243,0.340785) --
(0.817417,0.326526) --
(0.819495,0.312107) --
(0.821476,0.297531) --
(0.823359,0.282806) --
(0.825144,0.267936) --
(0.826829,0.252928) --
(0.828415,0.237788) --
(0.829901,0.222524) --
(0.831286,0.207141) --
(0.832570,0.191647) --
(0.833753,0.176050) --
(0.834835,0.160358) --
(0.835814,0.144577) --
(0.836691,0.128717) --
(0.837466,0.112786) --
(0.838137,0.096791) --
(0.838706,0.080743) --
(0.839172,0.064649) --
(0.839534,0.048519) --
(0.839793,0.032361) --
(0.839948,0.016185) --
(0.840000,0.000000);
\node[ink,anchor=west] at (.735,.85) {\(g_{K_{h_4}}(\xi)\)};
\fill[rust] (.44444444,.81994647) circle[radius=2pt];
\fill[rust] (.55555556,.81994647) circle[radius=2pt];
\end{tikzpicture}
\par\smallskip
\refstepcounter{figure}\label{fig:gap}
\small\raggedright\textbf{\color{sea}Figure \thefigure.}\enspace A fixed planar level with \(A=25,\ C=4\)
and \(h_4=100/21\). The two intervals are marked in teal. The quadratic
polynomial of Section~\ref{sec:four} gives the same rate at \(B=9\)
and \(B^\prime=36/5\). See Section~\ref{sec:example} for the launches.
\end{minipage}\par\medskip

\section{The limiting orbit and the dimension of the path}\label{sec:planar}
Let \(F=T|_{\M_0}\). A projection into the plane is defined near
\(\M_0\) by
\begin{equation}\label{eq:proj}
 \pi(q,v)=\left(\frac{(x,z)}{\sqrt{1-y^2/B}},
                  \frac{(v_x,v_z)}{\sqrt{1-v_y^2}}\right).
\end{equation}
We identify planar states with their lifts to \(y=v_y=0\) and measure
distances in the ambient position and velocity coordinates.

\begin{theorem}[Asymptotic phase]\label{th:phase}
For \(X\in\Sg\), there are unique planar states \(a_+,a_-\) such that,
as \(j\to+\infty\) and \(j\to-\infty\), respectively,
\begin{equation}\label{eq:phase}
 \|\pi T^j X-F^j a_\pm\|=O(e^{-2\lambda(h)|j|}),\qquad
 \|T^j X-F^j a_\pm\|\asymp e^{-\lambda(h)|j|}.
\end{equation}
Both states have planar integral \(H=AC(N\cdot v)^2=h\).
\end{theorem}
\begin{proof}
Parameterize the ellipse by
\((x,z)=(\sqrt A\cos\theta,\sqrt C\sin\theta)\).
Let \(s\) be oriented arclength and \(p\) the tangential component of
velocity. Then
\begin{equation}\label{eq:H}
 H=(C\cos^2\theta+A\sin^2\theta)(1-p^2).
\end{equation}
For \(C<h<B\), the level \(L_h=\{H=h\}\) is a compact regular
one-manifold away from grazing. Indeed a critical point in this range
would require \(p=0\) and \(\sin\theta\cos\theta=0\), giving \(C\) or
\(A\). It consists of two circles, one above and one below \(z=0\),
by joining the two graphs for \(p\) at \(p=0\).

The length of a chord has differential \(-p\dd s+p'\dd s'\) in its
endpoint coordinates. Taking an exterior derivative gives preservation
of \(\dd s\wedge\dd p\) by \(F\). Since \(F\) also preserves \(H\),
it transports the Hamiltonian vector field of \(H\) to itself. On
\(L_h\) this field never vanishes. Giving it unit length defines an
intrinsic metric for which \(F\) acts isometrically between components.

Write \(X_j=T^j X\). By \eqref{eq:length} and Theorem~\ref{th:sharp}
the tails stay away from grazing and approach the planar set. In the
local coordinates \((\pi X,y,v_y)\) both \(\pi T X-F\pi X\) and
\(H(\pi X)-AC(N\cdot v)^2\) vanish at \(y=v_y=0\) and are even under
\((y,v_y)\mapsto(-y,-v_y)\). Smoothness and Taylor's theorem give
\[
 \|\pi X_{j+1}-F\pi X_j\|+|H(\pi X_j)-h|=O(\rho_j^2).
\]
By regularity, projection along the rescaled gradient
\(\nabla H/|\nabla H|^2\) to \(L_h\) moves \(\pi X_j\) by \(O(\rho_j^2)\).
Call the resulting points \(b_j\). Smoothness and compactness give
\[
 d(b_{j+1},F b_j)=O(e^{-2\lambda(h)|j|})
\]
in the intrinsic metric, since nearby points on this compact level
lie on the same component with locally comparable distances.
Consequently the points \(F^{-j} b_j\) lie eventually on one component
of each tail, and their successive distances are summable there.
The two limits are \(a_+,a_-\). Summing the geometric remainders and
using the isometry gives the first estimate of \eqref{eq:phase}.
The normal coordinates and Theorem~\ref{th:sharp} give both bounds
in the second. Any other asymptotic planar orbit must have \(H=h\) by
continuity. The isometry forces equality of its phase with the one
just constructed.
\end{proof}

\begin{corollary}[Finite foldings]\label{cor:fold}
Except for at most countably many \(h\in(C,B)\), no tail of an orbit
in \(\Sg\) is contained in a finite union of affine planes. In particular
one cannot make it planar by applying any finite choice of rigid motions
to its pieces.
\end{corollary}
\begin{proof}
Successive planar impacts alternate between the two components. Indeed, \eqref{eq:integrals} in the plane gives
\(I_z=(h-C)/(A-C)>0\). At the intersection of the chord's line with
\(z=0\) this reads \(v_z^2(1-x^2/(A-C))>0\), so that intersection
is interior. If any point of \(L_h\) is periodic of period \(k\), then
\(k\) is even and \(F^k\) is the identity on its component. Indeed it
commutes with the nonvanishing Hamiltonian flow, which sweeps out
the component. Conjugating by \(F\) gives the same conclusion on the
other component.

Test this identity at the analytic family of planar states
\(z=\sqrt C,\ x=0,\ p=\sqrt{1-h/A}\). For each fixed \(k\), return
after \(k\) collisions is an analytic equality in \(h\). It fails at
\(h=C\), where the line goes through a focus of the planar ellipse.
To see nonreturn directly, the focal reflection property makes each
successive chord pass through the alternate focus. In the parameter
\(t=\tan(\theta/2)\) the other intersection of a line through a focus
\(x=\pm c\), \(c=\sqrt{A-C}\), has parameter
\(-(\sqrt A\mp c)/((\sqrt A\pm c)t)\), by the chord equation.
Two steps multiply \(t\) by a fixed positive factor different from one,
and the test state has \(t=1\). The finite iterates extend analytically
there because none is grazing. Thus the zero set for each \(k\) is
discrete, and their union is countable.

For any other \(h\), \(F^2\) acts on each circle by an irrational
translation in Hamiltonian flow time. The planar orbit has infinitely
many limiting positions on the ellipse. By Theorem~\ref{th:phase} the
spatial tail has the same limiting positions. A plane distinct from
\(y=0\) contains at most two points of that ellipse. Impacts lying
exactly in \(y=0\) belong to the finite set \(E\cap\HH\). Thus even
allowing the plane \(y=0\) in the union cannot account for the limit
set. Taking inverse images of one plane under finitely many rigid
motions gives the last assertion.
\end{proof}

\subsection{Periodic levels in the limiting plane}
\begin{proposition}\label{prop:dense}
The parameters \(h\in(C,B)\) for which \(L_h\) is filled by periodic
planar orbits form a countable dense set.
\end{proposition}
\begin{proof}
Countability was proved in Corollary~\ref{cor:fold}. On the upper
circle \(F^2\) is a translation in Hamiltonian time. Its shift divided
by the circle period is a real analytic function with values in
\(\R/\mathbb Z\). To see this locally, use the test point of
Corollary~\ref{cor:fold} as the origin of time. The flow is analytic
and nonvanishing, and the implicit function theorem applied at the
return to this transverse section and at \(F^2\) of the origin gives
local analytic choices for the period and shift.

The shift is nonconstant. Indeed put
\(V(\theta)=C\cos^2\theta+A\sin^2\theta\).
On the \(p>0\) arc, \(\dd s=\sqrt V\dd\theta\) and the absolute time
element is
\[
 \frac{|\dd s|}{|\partial_p H|}
       =\frac{|\dd\theta|}{2\sqrt{V(\theta)-h}}.
\]
The period diverges as \(h\downarrow C\), by integrating near the
turning point \(\sin^2\theta=(h-C)/(A-C)\). At \(h=C\), the positive
tangent test state at \(\theta=\pi/2\) goes through the left focus,
then the right. The two-step image has
\(\tan(\theta'/2)=((\sqrt A-c)/(\sqrt A+c))^2\), where \(c=\sqrt{A-C}\),
and again points toward the left focus. Its tangential component is
positive, since the dot product with the increasing tangent has sign
\(\sin\theta'(A\cos\theta'+c\sqrt A-C\cos\theta')>0\).
The two points therefore remain on a compact subarc of \(p>0\)
away from the endpoints for \(h\) close to \(C\). The time between them
on this arc stays bounded. The normalized shift tends to zero modulo
one, yet is nonzero nearby. Analyticity now gives nonconstancy on
every open subinterval. Each such interval contains a parameter with
rational shift, which proves density.
\end{proof}

\section{Reading spatial decay from planar trajectories}\label{sec:legendre}
The launch orbit cannot be periodic, since \(W\) increases at each
collision. Its planar limit may be periodic or aperiodic. The normal
variation of length measures the same exponent in both cases.

\subsection{Stationarity and the discrete Legendre transforms}
Fix two adjacent neighbors \(a,b\) of a vertex \(q\) on a smooth
strictly convex plane curve. The level sets of
\(q\mapsto|q-a|+|q-b|\) above \(|a-b|\) are ellipses with foci \(a,b\).
Tangency to the table is stationarity of the perimeter in that vertex.
The same construction uses a prolate spheroid in space.

\par\medskip\noindent
\begin{minipage}{\linewidth}
\centering\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round]
\begin{scope}[x=.54cm,y=.54cm]
\draw[hair] (-5.2,0)--(5.2,0);
\draw[slate,semithick] (0,0) ellipse[x radius=5,y radius=3];
\draw[sea,line width=.95pt] (-4.969231,-0.332308) --
(3.000000,2.400000) --
(4.529412,-1.270588);
\fill[ink] (3,2.4) circle[radius=1.45pt] node[above right] {\(q\)};
\fill[rust] (-4,0) circle[radius=1.6pt] node[below right] {\(F_-\)};
\fill[rust] (4,0) circle[radius=1.6pt] node[below left] {\(F_+\)};
\node[slate] at (0,-3.64) {Reflecting ellipse};
\end{scope}
\begin{scope}[shift={(7.52cm,.32cm)},scale=1.305]
\draw[slate,semithick] (0,0) circle[radius=1];
\draw[rust,semithick,dashed] (0,-.28) ellipse[x radius=1.6,y radius=1.28];
\draw[hair] (-.98,1)--(.98,1);
\draw[sea,line width=.95pt] (-.96,-.28)--(0,1)--(.96,-.28);
\fill[ink] (0,1) circle[radius=1.2pt] node[above] {\(q\)};
\fill[rust] (-.96,-.28) circle[radius=1.3pt] node[left] {\(a\)};
\fill[rust] (.96,-.28) circle[radius=1.3pt] node[right] {\(b\)};
\node[slate] at (0,-1.75) {Auxiliary ellipse};
\end{scope}
\end{tikzpicture}
\par\smallskip
\refstepcounter{figure}\label{fig:two}
\small\raggedright\textbf{\color{sea}Figure \thefigure.}\enspace Two roles of the ellipse.
On the left the foci are fixed by the table. On the right the circle
is the table and its neighboring vertices \(a,b\) are the foci of a
dashed level curve tangent at \(q\).
\end{minipage}\par\medskip

A cyclically ordered inscribed polygon of maximal perimeter gives a
periodic orbit \cite{tab}. For \(n\ge3\), maximize over the compact
space of weakly cyclically ordered \(n\)-tuples. An all-equal tuple
has zero length. If adjacent vertices coincide, remove one copy and
insert a point between two distinct neighbors. Strict convexity
strictly increases the length. The maximum is therefore stationary.
The crossed polygon in Section~\ref{sec:four} illustrates why the
stationarity equations also matter outside this order class.

Let \(L(q,q')=|q'-q|\), and regard derivatives in each argument as
covectors on the boundary. The two discrete Legendre transforms
\cite{mw} are
\[
 \mathbb F^- L(q,q')=(q,-D_1L(q,q')),\qquad
 \mathbb F^+ L(q,q')=(q',D_2L(q,q')) .
\]
They record the tangential parts of the unit chord velocity at the
two ends. At a stationary polygon
\[
 D_2L(q_{i-1},q_i)=-D_1L(q_i,q_{i+1}).
\]
Equality of tangential momenta, unit speed and the inward choice of
the next ray give exactly the specular law. Thus the auxiliary ellipse
is the geometric form of momentum matching. The Legendre transforms
supply the phase variables.

\smallskip
\noindent\textbf{The dual orbit.}
Put \(S=\operatorname{diag}(\sqrt A,\sqrt B,\sqrt C)\).
The flight and reflection equations are
\[
 q_{i+1}-q_i=\ell_i v_i,\qquad
 v_{i-1}-v_i=\kappa_i S^{-2}q_i,\qquad
 \kappa_i=\frac{2J}{|D_0q_i|^2}>0 .
\]
The points \(\widehat q_i=S v_i\) form a second billiard
trajectory on the same ellipsoid, with
\(\widehat v_i=-S^{-1}q_{i+1}\).
The edge and reflection equations above interchange
\(\ell_i\) and \(\kappa_i\) up to an index shift. Applying this
transformation twice gives \((-q_{i+1},-v_{i+1})\), the classical
ellipsoidal duality \cite[Proposition~3]{ves88}, \cite{ves,dual}. It applies to open trajectories
as well. In this notation the measured transverse norm is simply
\begin{equation}\label{eq:rhodual}
 \rho_i^2=(y_i^2+\widehat y_i^2)/B .
\end{equation}
Thus a small value of the norm requires simultaneous flatness of
the position polygon and its dual. The two orbits even share all
three \(I_i\). To check this, insert \((Sv,-S^{-1}q)\) and \((q,v)\)
in \eqref{eq:integrals} with \(q=q_{i+1}\) and \(v=v_i\). The change
in the summand for the pair of components \(k,l\) of \(I_k\) is
\(v_k^2 q_l^2/a_l-v_l^2 q_k^2/a_k\). Summing over \(l\ne k\) cancels
the change of the leading square, since \(q\T D_0q=|v|^2=1\).

\subsection{The transverse equation on any planar orbit}\label{sec:normal}
Take consecutive vertices \(q_i=(x_i,0,z_i)\) of a planar orbit
on \(L_h\). A displacement in the middle coordinate is parametrized by
\[
 q_i(\eta_i)=\big(x_i\sqrt{1-\eta_i^2/B},\,\eta_i,\,
                       z_i\sqrt{1-\eta_i^2/B}\big).
\]
Each edge is perpendicular to the first displacement. Along
\(t\mapsto q_i(t\eta_i)\) the acceleration is \(-q_i\eta_i^2/B\).
Pairing it with \(v_{i-1}-v_i=\kappa_i D_0q_i\) gives the second
variation of length
\begin{equation}\label{eq:hess}
 \sum_{\mathrm{edges}\ i}\frac{(\eta_{i+1}-\eta_i)^2}{\ell_i}
             -\sum_{\mathrm{free}\ i}\frac{\kappa_i}{B}\eta_i^2 .
\end{equation}
For an open arc the endpoints are fixed. For a periodic polygon all
vertices are free and indices are cyclic. In both cases we vary only
the transverse coordinates.

Write \(b_i=(\eta_{i+1}-\eta_i)/\ell_i\). For a variable \(\xi\) define
\begin{equation}\label{eq:mat}
 L_i(\xi)=
 \begin{pmatrix}1&0\\-\kappa_{i+1}\xi&1\end{pmatrix}
 \begin{pmatrix}1&\ell_i\\0&1\end{pmatrix},
 \qquad M_n(\xi)=L_{n-1}(\xi)\cdots L_0(\xi) .
\end{equation}
At \(\xi=1/B\), the Jacobi equations of \eqref{eq:hess} give
\((\eta_{i+1},b_{i+1})\T=L_i(1/B)(\eta_i,b_i)\T\).
These are also the normal derivatives of flight and reflection.
Indeed the changes of \(\ell_i\) and \(\kappa_{i+1}\) in the
normal equations multiply the unperturbed \(v_{i,y}\) and \(y_{i+1}\),
both zero. The planar orbit, \(\ell_i\) and \(\kappa_i\) are
independent of \(B\) when \(A,C,h\) are fixed.

\smallskip
\noindent\textbf{The difference operator and its spectral parameter.}
Eliminating \(b_i\) gives the operator in Veselov
\cite[Theorem~8, Eqs.~(33)--(37)]{ves88}, also described in
\cite[Chapter~I, \S3]{ves}. In the convention
\(a_i^*(\eta_{i+1}-\eta_i)-b_i^*(\eta_i-\eta_{i-1})=\xi\eta_i\),
our coefficients are
\[
 a_i^*=-1/(\kappa_i\ell_i),\qquad
 b_i^*=-1/(\kappa_i\ell_{i-1}).
\]
Indeed the coordinate sequences \(x_i,z_i\) solve this same equation
at \(1/A,1/C\), by reflection. The remaining nonzero branch point in
the planar curve is \(1/h\). To check the normalization in his
Eq.~(37), the planar first integrals give
\[
 \frac{I_x}{A\xi-1}+\frac{I_z}{C\xi-1}
  =\frac{h\xi-1}{(A\xi-1)(C\xi-1)} .
\]
Thus the quartic \(\mathcal D_h\) is already present in this
description. Here the missing spatial coordinate selects an
evaluation point \(1/B\) inside its gap.

\smallskip
\noindent\textbf{Relation to a discrete Lax pair.}
The moving matrix in Fedorov's formula \cite[Eq.~(10)]{fedmatrix}
already contains \eqref{eq:mat}. Write \(t=1/\xi\),
\(H_i^*=v_i\T D_0v_i\) and \(\beta_i=q_i\T D_0v_i\).
For zero potential his reflection coefficient is
\(\mu=-\kappa_{i+1}\) by \cite[Eq.~(9)]{fedmatrix}.
As \(\ell_i=-2\beta_i/H_i^*\), his moving matrix
\(\mathsf M_i^{\mathrm F}(t)\) satisfies
\[
 \frac{\mathsf M_i^{\mathrm F}(t)}{-H_i^*t}
 =\frac{1}{-H_i^*t}
  \begin{pmatrix}
   -H_i^*t+2\beta_i\mu&H_i^*\mu\\
   -2\beta_i t&-H_i^*t
  \end{pmatrix}
 =\big(L_i(1/t)^{-1}\big)\T .
\]
This comparison uses only the displayed moving matrix. The normal
derivative is derived directly above. The trace of the ordered product is unchanged by inverse transpose
because every normalized factor has determinant one.

\begin{theorem}[Growth without periodicity]\label{th:open}
For every planar initial state \(X\in L_h\) the transverse derivative
has two invariant line fields. On one line the norm of the \(n\)-step
image of a unit vector is comparable to \(e^{-n\lambda(h)}\), on the
other to \(e^{n\lambda(h)}\). In particular
\begin{equation}\label{eq:growth}
 \|M_n(1/B)\|\asymp e^{n\lambda(h)},\qquad n\ge1.
\end{equation}
The constants are uniform in the initial phase and for \(h\) in
compact subintervals of \((C,B)\).
\end{theorem}
\begin{proof}
With the planar projection \eqref{eq:proj} fixed, the quadratic part
of \(I_y\) in \((y,v_y)=(a,b)\) is
\begin{equation}\label{eq:null}
 Q_X(a,b)=b^2-\frac{(x b-a v_x)^2}{A-B}
             +\frac{(a v_z-z b)^2}{B-C}.
\end{equation}
Its symmetric matrix has determinant \((h-B)/((A-B)(B-C))<0\),
using \(h=C+(A-C)v_z^2-(xv_z-zv_x)^2\). The identity \(I_y\circ T=I_y\)
gives \(Q_{FX}\circ L_0(1/B)=Q_X\). Thus the derivative transports
the pair of null lines, whose angle stays bounded away from zero on
each compact range under consideration.

Fix either null line and take a Euclidean unit vector \(u\) on it.
There are states \(X_\epsilon\in\Sg\) with \(\pi X_\epsilon=X\),
normal coordinates \(\epsilon u+O(\epsilon^2)\) and
\(h_\epsilon\to h\). The nearby level may vary with \(\epsilon\).
To see this, set
\((y,v_y)=\epsilon(\cos t,\sin t)\), divide \(I_y\) by
\(\epsilon^2\), and apply the implicit function theorem at the
simple angular zero of \(Q_X\). Inward transversality persists.

By \eqref{eq:sharp}, \(|W(X_\epsilon)|\to\infty\). Pass to one
sequence with fixed sign \(\sigma\). For each \emph{fixed} \(n\)
the sign is unchanged after \(n\) steps for all sufficiently small
\(\epsilon\) on this sequence. Divide the estimates \eqref{eq:sharp}
at the two ends, use \eqref{eq:rate}, take square roots and let
\(\epsilon\to0\). This gives
\begin{equation}\label{eq:linearcompare}
 \frac{\|M_n(1/B)u\|_B}{\|u\|_B}\asymp e^{-\sigma n\lambda(h)},
 \qquad \|(a,b)\|_B^2=a^2/B+b^2 .
\end{equation}
More explicitly, if \(c_-,c_+\) bound
\(\rho^2\exp(\gb|W|)\) on a slightly larger compact interval of levels,
the constants in \eqref{eq:linearcompare} are
\(\sqrt{c_-/c_+}\) and \(\sqrt{c_+/c_-}\), independent of \(n\).
Thus the same estimate holds for each \(n\) without a Taylor
remainder uniform in \(n\).

The determinant of the product is one. The angle bound at both ends
forces the product of the two image norms to stay bounded above and
below. Thus exactly one null line contracts and the other expands.
The forward growth rule labels them invariantly. These lines depend
continuously on \(X\), since on compact level ranges a sufficiently
long fixed product separates the contracting line from the expanding
one by a strict norm inequality. The uniform angle bound gives
\eqref{eq:growth}.
\end{proof}

\begin{corollary}[Four minors of an open arc]\label{cor:open}
For \(n+2\) consecutive vertices \(q_0,\ldots,q_{n+1}\) on a planar
orbit with \(X\in L_h\), \(n\ge2\), let \(H_n\) be the
transverse length Hessian on vertices \(1,\ldots,n\).
Set \(D_{i,j}=\det H_n[i{:}j,i{:}j]\prod_{l=i}^j\ell_l\),
using inclusive indices and the value one for an empty interval.
Then, with the uniformity of Theorem~\ref{th:open},
\[
 \max_{\substack{i=1,2\\ j=n-1,n}} |D_{i,j}|
       \asymp e^{n\lambda(h)} .
\]
\end{corollary}
\begin{proof}
Put \(E_i=\left(\begin{smallmatrix}1&\ell_i\\1&0\end{smallmatrix}\right)\).
It takes \((\eta_i,b_i)\) to \((\eta_{i+1},\eta_i)\).
The tridiagonal determinant recurrence gives
\[
 E_n M_n(1/B) E_0^{-1}=
 \begin{pmatrix}
 D_{1,n}&-(\ell_1/\ell_0)D_{2,n}\\
 D_{1,n-1}&-(\ell_1/\ell_0)D_{2,n-1}
 \end{pmatrix}.
\]
Indeed each column follows
\(\eta_{i+1}=\ell_i(H_n)_{ii}\eta_i-(\ell_i/\ell_{i-1})\eta_{i-1}\)
from the corresponding initial basis vector, by expansion along
the last row. See also \cite{mol} for the transfer matrix method.
The first two length identities in \eqref{eq:length} apply also
on \(L_h\), where \(I_y=0\) and \(AC(N\cdot v)^2=h\). Thus
\(2C/\sqrt A\le\ell_i\le2\sqrt A\), so \(E_i,E_i^{-1}\) are uniformly
bounded. This proves the assertion.
\end{proof}

\subsection{Half a period and the Pell polynomial}\label{sec:pell}
Suppose that \(L_h\) is periodic of least period \(N=2m\).
Here \(m\ge2\), since two-periodic planar orbits are axial.
Its confocal caustic has parameter \(h\), by the planar version of
\eqref{eq:disc} at \(t=h\). For a chord parallel to an asymptote this
tangency is understood projectively. Use the quartic
\(\mathcal D_h\) from Section~\ref{sec:gap}. The existence of a polynomial Pell solution of degrees \(m,m-2\)
is the even-period criterion of Dragovi\'c and Radnovi\'c
\cite[Theorem~3.1(a)]{pell}. We identify the polynomial directly
from the transverse equation and evaluate it in the gap.

\begin{theorem}[Half-period trace]\label{th:pell}
The polynomial \(p_m(\xi)=\tfrac12\operatorname{tr} M_m(\xi)\)
has degree \(m\), satisfies \(p_m(0)=1\), and is independent of the
starting phase. There is a real polynomial \(q_{m-2}\) of degree
\(m-2\) such that
\begin{equation}\label{eq:pell}
 p_m^2-\mathcal D_h q_{m-2}^2=1,\qquad
 \lambda(h)=\frac{1}{m}\operatorname{arcosh}|p_m(1/B)|.
\end{equation}
\end{theorem}
\begin{proof}
The coordinate sign changes in the \(xz\) plane commute with \(F\).
On either circle of \(L_h\) the reflection \(R_x:(x,z)\mapsto(-x,z)\),
acting also on velocities, is a fixed-point-free involution.
A fixed state would have \(x=v_x=0\), forcing \(h=A\).
It preserves the Hamiltonian time coordinate up to translation,
since its cotangent lift is symplectic and preserves \(H\).
It is therefore translation by half the circle period.

When \(m\) is even, \(F^m\) preserves each circle and its square
is the identity. If it fixed a point, it would fix that entire circle
and hence the other one by conjugation, contradicting minimality.
It is therefore the half-translation \(R_x\). When \(m\) is odd, \(R_z F^m\)
preserves each circle and squares to the identity. It is a translation,
hence the identity or \(R_x\). In either case the same sign change
works on both circles by conjugation with \(F\). Thus
\(\ell_{i+m}=\ell_i,\ \kappa_{i+m}=\kappa_i\), and
\(M_{2m}(\xi)=M_m(\xi)^2\). At zero the factors are shears.
The leading trace coefficient is
\((-1)^m\prod_{i=0}^{m-1}\kappa_{i+1}\ell_i\ne0\)
by multiplication of the rank-one leading terms in \eqref{eq:mat}.

Let \(Q\) be the matrix in \eqref{eq:null} with \(B=1/\xi\).
Each simultaneous sign change of a position component and its velocity
leaves the corresponding square in \eqref{eq:null} unchanged. Hence
\(M_m\T Q M_m=Q\) for \(1/A<\xi<1/h\), by applying the
conservation law with that middle semiaxis. This is a rational
identity. Write \(Y=M_m-p_m I\). Since \(\det M_m=1\),
\(M_m^{-1}=2p_m I-M_m\), so \(QY\) is skew-symmetric. Writing \(u\)
for its upper right entry gives
\[
 (\det Q)(1-p_m^2)=u^2,\qquad
 -\det Q=\frac{h}{AC}
 \frac{\mathcal D_h(\xi)}{(\xi-1/A)^2(\xi-1/C)^2}.
\]
Consequently \(p_m^2-1=\mathcal D_h q^2\), where
\[
 q=\sqrt{AC/h}\,\frac{(\xi-1/A)(\xi-1/C)u}{\mathcal D_h(\xi)} .
\]
A finite pole of \(q\) would persist in \(\mathcal D_h q^2\), since
\(\mathcal D_h\) is square-free. Thus \(q\) is a polynomial of degree
\(m-2\) by degree comparison.

Choose the branch of \(\sqrt{\mathcal D_h}\) asymptotic to \(\xi^2\)
off \(K_h\). It exists by pairing the two endpoints of each interval.
Choose the sign of \(q_{m-2}\) so that the leading terms add in
\(\Phi=p_m+\sqrt{\mathcal D_h}\,q_{m-2}\). Its inverse is given
by the opposite sign. Consequently \(\Phi\) has no finite zero off
\(K_h\), its boundary modulus is one on both intervals, and it
has a pole of order \(m\) at infinity. By uniqueness,
\(\log|\Phi|=m g_{K_h}\). In the real gap \(\Phi\) is real, so
\[
 |p_m(\xi)|=\cosh\!\big(m g_{K_h}(\xi)\big).
\]
Theorem~\ref{th:green} gives the rate. All starting phases now have
the same polynomial square on an interval. The normalization at zero
fixes the sign.
\end{proof}

There is a direct check on the normalization. Repetition gives
\(M_{2mk}=M_m^{2k}\). Theorem~\ref{th:open} and the spectral radius
formula yield \(\operatorname{spr}(M_m(1/B))=e^{m\lambda(h)}\).
A real unimodular \(2\times 2\) matrix with spectral
radius above one has real reciprocal eigenvalues. Thus \(|p_m(1/B)|=\cosh(m\lambda(h))\) also follows
without using the Green function identity.

\smallskip
\noindent\textbf{Jacobi discriminant.}
For comparison with the periodic Jacobi equation
\cite[\S\S2.2--2.6]{dks}, put \(w_i=(-1)^i\sqrt{\kappa_i}\,\eta_i\).
The recurrence from \eqref{eq:hess}, with \(1/B\) replaced by \(\xi\),
becomes \(a_{i-1}w_{i-1}+d_iw_i+a_iw_{i+1}=\xi w_i\), with
\[
 a_i=(\ell_i\sqrt{\kappa_i\kappa_{i+1}})^{-1},\qquad
 d_i=(\ell_{i-1}^{-1}+\ell_i^{-1})/\kappa_i .
\]
The change from \((\eta_i,b_i)\) to \((w_{i+1},w_i)\) is invertible
and repeats after \(m\) steps up to \((-1)^m\). The \(m\)-step Jacobi
discriminant is thus \(2(-1)^m p_m\). The passage from a periodic discriminant to the
Green function is classical \cite[Eqs.~(2.21)--(2.22)]{dks}.
The half-period calculation identifies its sign and period directly
in the length variation. Theorem~\ref{th:open} also controls every
open product at irrational levels.

\begin{corollary}[Cyclic perimeter Hessian]\label{th:hill}
Let \(\mathcal B\) be the transverse perimeter Hessian of any
\(N\)-periodic polygon on \(L_h\). Then
\begin{equation}\label{eq:hill}
 \boxed{\displaystyle
 2+\det(\mathcal B)\prod_{i=0}^{N-1}\ell_i
  =\operatorname{tr}M_N(1/B)=2\cosh(N\lambda(h)).}
\end{equation}
The normal multipliers are \(e^{\pm N\lambda(h)}\). For a primitive
period \(N=2m\), replace \(1/B\) by \(\xi\) in \eqref{eq:hess}
to obtain \(\mathcal B_\xi\). Then
\begin{equation}\label{eq:factored}
 \det(\mathcal B_\xi)\prod_{i=0}^{2m-1}\ell_i
    =4\mathcal D_h(\xi)\,q_{m-2}(\xi)^2 .
\end{equation}
\end{corollary}
\begin{proof}
For a primitive period,
\(\operatorname{tr}M_{2m}=4p_m^2-2\), proving the sign and the
second equality. Repetitions give powers of the same return matrix.
For the first equality apply the scalar discrete Hill formula
\cite[Theorem~2.1]{hill}. To check the sign, impose
\(\eta_{i+N}=\zeta\eta_i\) in the Jacobi equations. The corner entries
of \(\mathcal B(\zeta)\) acquire factors \(\zeta^{\pm1}\).
Here \(N\ge4\). A permutation using just one corner must continue
around the entire cycle, by the tridiagonal pattern. The two possibilities contribute
\(-\zeta^{\pm1}/\prod_i\ell_i\). Hence
\[
 \det\mathcal B(\zeta)=\det\mathcal B+
             \frac{2-\zeta-\zeta^{-1}}{\prod_i\ell_i}.
\]
At a multiplier the determinant vanishes and
\(\zeta+\zeta^{-1}=\operatorname{tr}M_N(1/B)\).
Now \eqref{eq:factored} follows from \eqref{eq:pell} on the gap
and hence as a polynomial identity.
\end{proof}

\begin{corollary}[A measurement over one period]\label{cor:ratio}
Suppose \(L_h\) is periodic with period \(N\). Every spatial orbit
in \(\Sg\) at that parameter satisfies
\begin{equation}\label{eq:ratio}
 \lim_{j\to+\infty}\frac{R_{j+N}}{R_j}=e^{-N\lambda(h)} .
\end{equation}
\end{corollary}
\begin{proof}
Fix a residue \(i\) modulo \(N\) and put \(r_0=e^{-N\lambda(h)}\).
The normal vectors \(u_k=(y_{i+kN},v_{i+kN,y})\) satisfy
\(\|u_k\|\asymp r_0^k\) by Theorem~\ref{th:sharp}.
By Theorem~\ref{th:phase} the full states are \(O(r_0^k)\) from one
fixed phase of the limiting polygon. Taylor expansion of \(T^N\)
therefore gives
\[
 u_{k+1}=M_N(1/B) u_k+O(r_0^{2k}),
\]
using the return matrix at this phase. The derivative from planar
to normal variables vanishes by invariance of the plane.
In the stable eigendirection, divide by \(r_0^{k+1}\), using
Corollary~\ref{th:hill}. The scaled increments are \(O(r_0^k)\), hence
summable. In the unstable direction, summing backwards from infinity
bounds the component by a constant times
\(\sum_{l\ge0}r_0^{l+1}r_0^{2(k+l)}=O(r_0^{2k})\).
The stable tail after rescaling is \(O(r_0^k)\).
Thus \(u_k=r_0^k(a,b)+O(r_0^{2k})\), with \((a,b)\ne0\) by the
lower bound. If the limiting edge at this phase has length \(\ell\), smoothness
gives \(\ell_{i+kN}=\ell+O(r_0^k)\). Using the flight equation and
the Lipschitz property of the absolute value gives
\[
 R_{i+kN}=r_0^k\frac{|a|+|a+\ell b|}{\sqrt B}+O(r_0^{2k}).
\]
The leading coefficient is positive. All residue classes give the
same ratio limit.
\end{proof}

\subsection{A closed form from four impacts}\label{sec:four}
Suppose \(A>2C\) and \(h_4=AC/(A-C)<B\). Set
\[
 r_*=\sqrt{A-C},\qquad x_*=\frac{\sqrt{A(A-2C)}}{r_*},
 \qquad z_*=\frac{C}{r_*}.
\]
In the \(xz\) section the four successive vertices
\[
 (x_*,z_*),\quad(-x_*,-z_*),\quad(-x_*,z_*),\quad(x_*,-z_*)
\]
form a crossed quadrilateral. Direct substitution gives alternating
lengths \(2r_*,2C/r_*\), common \(\kappa_i=A/r_*\) and \(J=1/r_*\),
verifying reflection and \(H=h_4\). The two-step product in \eqref{eq:mat} gives
\[
 p_2(\xi)=1-\frac{2A^2}{A-C}\xi(1-C\xi),\qquad
 q_0^{\rm Pell}=\frac{2A^2 C}{A-C}.
\]
Since \(A^2(B-C)-B^2(A-C)=(A-B)((A-C)B-AC)>0\),
\(p_2(1/B)<-1\). Theorem~\ref{th:pell} gives
\begin{equation}\label{eq:four}
 \lambda(h_4)=\operatorname{arcosh}
                 \left(\frac{A}{B}\sqrt{\frac{B-C}{A-C}}\right).
\end{equation}
This self-intersecting orbit illustrates why stationarity matters
beyond ordered perimeter maximizers. A nonplanar ray through \(P\)
with \(|v_z^0|=C/\sqrt{(A-C)(B-C)}\) approaches a four-periodic orbit
at each end, with the rate \eqref{eq:four}. The phase need not be the
one used to evaluate the formula.

\subsection{The long diameter as an endpoint}\label{sec:endpoint}
The limit in \eqref{eq:ends} also has a planar interpretation, now
in the \(xy\) ellipse with foci \((\pm b,0)\), where
\(a=\sqrt A\) and \(b=\sqrt{A-B}\). Put
\(\chi=(a-b)/(a+b)\). The chord calculation in
Corollary~\ref{cor:fold}, with \(C\) replaced by \(B\), shows that
two successive focal reflections multiply the half-angle parameter
by \(\chi^2\) or \(\chi^{-2}\). For a nonaxial focal trajectory,
\(y=2\sqrt B\,t/(1+t^2)\) therefore gives
\[
 |y_j|\asymp\chi^{|j|},\qquad
 -\log\chi=\lim_{h\downarrow C}\lambda(h).
\]
The phase shifts in \cite[Eqs.~(6.11)--(6.12)]{fed} give
the same value, as detailed in Appendix~\ref{app:fed}.
The same \(\chi\) is the modulus of the contracting root of the
one-step transverse recurrence along the long diameter, derived in
Theorem~\ref{th:generic} below. For the two-impact return the modulus
is \(\chi^2\). This identifies the endpoint exponent without applying
a regular-level argument at a singular value.

\section{Admitting a ray through an aperture}\label{sec:hole}
A point \(X=(q,v)\in\M\) with \(q\) in the opening describes an
incoming ray by extending its first segment backwards into the exterior.
In particular the entry is transverse. At the opening only the inward
state is prescribed. All later impacts obey the ordinary reflection law.

Tabachnikov asked for the largest possible dimension of a trapped
ray family \cite[Tabachnikov, Problem~1]{problems}. O'Malley
\cite[Theorem~1.1]{omalley} attains \(2n-3\) parameters with a
truncated surface of revolution and excludes an open trapped family
by recurrence. His families are smooth embedded submanifolds. In dimension three this already gives three parameters.
Here the reflecting surface is a \emph{prescribed} triaxial ellipsoid.
We vary only the opening. We also bound the Hausdorff dimension
of the entire captured set and each direction section. Empty interior
alone would give neither bound.

\begin{theorem}[An aperture with a family of captured rays]\label{th:hole}
Given \(h_*\in(C,B)\) and \(\epsilon>0\), there is a relatively open
aperture of diameter less than \(\epsilon\) through which a smooth
three-dimensional patch of incoming states is permanently captured.
The rates on this patch contain an open interval about \(\lambda(h_*)\).
For every aperture the set of all permanently captured incoming states
has zero flux.
\end{theorem}
\begin{proof}
Choose a launch through \(P\) with \(h=h_*\), \(v_y^0\ne0\). Choose
an impact \(q_*\) with nonzero \(y_*\), using its last occurrence as
the new time zero. This is possible by \eqref{eq:main}. All subsequent
impacts stay at a positive distance from \(q_*\), since the late ones
have \(|y_j|<|y_*|/2\) and the remaining list is finite.

This separation persists locally within \(\Sg\). Near the entry state,
\(h\) lies in a compact subinterval of \((C,B)\), and \(\rho_0\) is
bounded below. By \eqref{eq:sharp}, \(|W_0|\) is uniformly bounded.
Equations \eqref{eq:rate} and \eqref{eq:sharp} now give uniform decay
of the tail. Continuity of finitely many iterates handles the earlier
impacts. We may therefore fix a sufficiently small surface disk about
\(q_*\), shrink the neighborhood of the state so its base points lie
in the disk, and remove the disk. All subsequent hits avoid even its
closure.

For \(y\ne0\) the three linear forms \(v_y,\ xv_y-yv_x,\ yv_z-zv_y\)
are independent. In these variables \(I_y\) is a nondegenerate quadratic
form with two positive and one negative square. Its zero cone meets the
unit sphere transversely, since its gradient there is nonzero and
orthogonal to the radius. Thus the neighborhood in \(\Sg\) is a smooth
three-dimensional patch in the four-dimensional space \(\M\).
Vary \(v_z^0\) through the chosen value at \(P\), keeping the azimuth
fixed, and transport the corresponding launches to the chosen index.
They stay in the patch for small variations. Since \(v_z^0\ne0\),
their \(h\)'s and hence their rates cover an open interval.

The zero-flux statement uses the usual recurrence argument
\cite[\S2.2]{tab}, \cite[\S3]{omalley}.
In boundary coordinates the chord length has differential
\(-p\cdot\dd q+p'\cdot\dd q'\), where \(p,p'\) are the tangential
covectors. As in Section~\ref{sec:planar}, the closed billiard map
preserves the canonical volume on the unit cotangent disk bundle.
In orthonormal tangent coordinates this finite measure is
\[
 \dd\mu=|n(q)\cdot v|\dd S(q)\dd\omega(v),\qquad n=N/|N|,
\]
because orthogonal projection of the inward hemisphere onto the unit
disk has Jacobian \(|n\cdot v|\). Here \(\omega\) is solid angle.
Let \(U\) denote states based in any open aperture and
\(Z=U\setminus\bigcup_{j\ge1}T^{-j}U\). The sets \(T^k Z\),
\(k\ge0\), are pairwise disjoint by invertibility and nonreturn.
Their measures are equal and sum to at most \(\mu(\M)\).
Hence \(\mu(Z)=0\).
\end{proof}

The construction above may move the opening to a later chord. For
the original experiment one can usually put it exactly where the line
through \(P\) first enters.

\begin{theorem}[Entry on the original line]\label{th:generic}
For almost every unit direction through \(P\), an arbitrarily small
aperture about the backward intersection \(q_0\) admits the original
ray and is never revisited. The aperture may depend on the direction.
Among directions with \(v_y^0v_z^0\ne0\), those
admitting such an aperture form an open dense subset. Almost every such ray also satisfies the
finite-folding conclusion of Corollary~\ref{cor:fold}.
\end{theorem}
\begin{proof}
For each \(j\ge1\), \(q_j\) is real analytic in the direction on the
unit sphere. Indeed the initial quadratic intersection has two distinct
roots and all finite reflections are transverse. We show that
\(y_j-y_0\) is never identically zero as a function of direction.

Put \(a=\sqrt A,\ b=\sqrt{A-B}\) and vary the direction as
\((\cos t,\sin t,0)\) about the positive \(x\)-axis. At \(t=0\)
write \(Y_j=\partial_t y_j\). The distances to the endpoints give
\(Y_0=-(a+b)\) and \(Y_1=a-b\). Each axial chord has length \(2a\).
At its terminal impact the variation of the transverse velocity
jumps by \(-2aY_j/B\), directly from the reflection law. Thus
\[
 Y_{j+1}+Y_{j-1}=(2-4A/B)Y_j,\qquad
 Y_j=Y_0\left(-\frac{a-b}{a+b}\right)^j .
\]
In particular \(Y_j\ne Y_0\). The zero set of a nontrivial real analytic
function has area zero \cite{mityagin}. Excluding the countably many
equalities \(y_j=y_0\) and the two exceptional great circles removes
only a null set. For every remaining direction \(y_0\ne0\) and
\(y_j\to0\), so \(q_0\) is separated from all later impacts. Such
separation is open by the uniform tail argument in
Theorem~\ref{th:hole}. Lastly, each exceptional value of \(h\) from
Corollary~\ref{cor:fold} removes at most two latitude circles.
\end{proof}

\subsection{The full set of entries and its direction sections}
Fix a relatively open aperture \(O\subset E\). Write
\[
 Z(O)=\{(q,v)\in\M:q\in O,\ q_j\notin O\text{ for all }j\ge1\},
 \qquad Z_q(O)=\{v:(q,v)\in Z(O)\}.
\]
We measure Hausdorff dimension in collision coordinates. They are also
smooth local coordinates on oriented lines, by transverse intersection.
Write \(n=N/|N|\) for the outward unit normal. The four umbilics are
\[
 \mathcal U=E\cap\HH=
 \left\{\left(\pm\sqrt{\frac{A(A-B)}{A-C}},0,
                   \pm\sqrt{\frac{C(B-C)}{A-C}}\right)\right\}.
\]

\begin{theorem}[Sharp dimension bounds]\label{th:dimension}
For every \(O\), \(\dim_{\mathrm H}Z(O)\le3\), and
\(\dim_{\mathrm H}Z_q(O)\le1\) at \emph{every} \(q\in O\).
For the arbitrarily small openings in Theorem~\ref{th:hole}
the first bound is attained, and the second is attained on an open
patch of entry points. At an umbilic \(q\), every sufficiently small
opening containing \(q\) satisfies
\begin{equation*}\tag{U}\label{eq:circle}
 Z_q(O)=\{v\in\mathbb S^2:n(q)\cdot v=-\sqrt{C/B}\}.
\end{equation*}
\end{theorem}

\begin{proof}[Proof away from the umbilics and for the full set]
Put \(D=\operatorname{diag}(A,B,C)\) and define
\[
 P_X(t)=\sum_i I_i\prod_{k\ne i}(a_k-t),\qquad
 \Psi(X)=I_x I_y I_z\,\operatorname{disc}_t P_X .
\]
We first show \(Z(O)\subset\{\Psi=0\}\).
By the rank-one determinant identity and \eqref{eq:disc},
\[
 P_X(t)=v^{\mathsf T}\operatorname{adj}(D-qq^{\mathsf T}-tI)v
       =\det\!\left((D-qq^{\mathsf T}-tI)|_{v^\perp}\right),
\]
where the last matrix represents the restricted quadratic form in
an orthonormal basis. Both roots are positive because \(D-qq^{\mathsf T}\)
is positive semidefinite with kernel \(\R N\) and \(N\cdot v\ne0\).
Off \(\{\Psi=0\}\) they are distinct and avoid all three \(a_i\).
These roots are the caustic parameters by \eqref{eq:disc}
\cite[Theorems 2, 5 and 6]{cr}. We give the regularity and recurrence
argument to account for every phase, including disconnected levels.

Represent the line by \((v,r)\), \(r=q-(q\cdot v)v\in v^\perp\).
Its symplectic form is canonical up to sign since
\(v\cdot\dd q=\dd(q\cdot v)-r\cdot\dd v\).
For a simple root \(\mu\) and its unit eigenvector \(w\in v^\perp\),
differentiation of the restricted form gives
\[
 \dd\mu=-2(r\cdot w)\,w\cdot\dd r-2(w\cdot Dv)\,w\cdot\dd v .
\]
Indeed, the in-plane rotation of \(w\) drops out by the eigenvector
equation, and its normal variation is \(-v(w\cdot\dd v)\).
In geodesic normal coordinates on the sphere aligned with the two
eigenvectors, these differentials occupy disjoint canonical pairs.
Neither vanishes, since \(r\cdot w=w\cdot Dv=0\) would give
\(Dw=\mu w\). Thus the roots are independent and commute.

Each common level is compact since \(P_X(0)=ABC(N\cdot v)^2\)
keeps it away from grazing. Its two commuting Hamiltonian fields
span the level. Their complete flows act transitively on each
component, making it a torus. There are finitely many components.
A power of \(T\) preserves each one and commutes with both flows,
so acts by translation. Every state therefore returns arbitrarily
close to itself, precluding capture through an open set.

At fixed \(q\) the discriminant is nontrivial in \(v\). For any
tangent direction the restricted form has rank one. Testing
\(v=(1,0,0)\) gives \(I_x\ge1\). If \(z\ne0\), it gives \(I_z<0\).
When \(z=0\), the coefficient of \(v_z^2\) is
\(1-x^2/(A-C)-y^2/(B-C)<0\).
The same test gives \(I_y<0\) when \(y\ne0\). At \(y=0\),
\[
 I_y=v_y^2\big(1-x^2/(A-B)+z^2/(B-C)\big).
\]
Thus \(\Psi(q,\cdot)\) is nontrivial except at \(\mathcal U\).
Testing on the whole sphere suffices by analyticity.

A nontrivial analytic function on a connected \(d\)-manifold has
zero set of Hausdorff dimension at most \(d-1\). In countably many
charts, stratify its zeros by the first nonzero derivative. Each
stratum is covered by regular zero hypersurfaces of derivatives one
order lower. Apply this to the connected four-dimensional \(\M\) and
to each inward hemisphere off \(\mathcal U\). The patch constructed
in Theorem~\ref{th:hole} has \(y\ne0\) after shrinking. Angular
transversality there makes its projection to \(E\) a submersion
with one-dimensional fibers. This proves sharpness.
\end{proof}

\subsection{Why the umbilic admits just one circle}
At \(q_0\in\mathcal U\) every line has \(I_y=0\), so the polynomial
test above gives no angular bound. Here \(h=AC(N\cdot v)^2
=B(n\cdot v)^2\in(0,B]\). The circle \(h=C\) is the classical
family of lines bi-asymptotic to the long diameter
\cite[Proposition 5.1 and p.~1166]{dfr}. To decide entry through
a hole one needs both return off this circle and a \emph{common}
separation from the entry on the circle.

\begin{proof}[Completion of the proof of Theorem~\ref{th:dimension}]
Use the closed table, including the incoming chord at \(q_0\).
First take \(v_y\ne0\). Use the line coordinates \(d_i,p_i,e_i\)
and auxiliary points \(Z_i\) of Appendix~\ref{app:fed}.
They are defined at every index since \(p_i=0\) would force the
orbit to be planar. At the umbilic, with \(R=\sqrt{A-B}\),
\(S=\sqrt{B-C}\), one has
\[
 Z_0=(\sqrt A\,R/x_0,\sqrt h\,Rz_0/(Sx_0)),\qquad
 Z_{-1}=((Z_0)_1,-(Z_0)_2).
\]
These formulas follow from \(y_0=0\) and the unchanged transverse
velocity at reflection.

The auxiliary billiard law extends here to \(0<h<B\).
For each fixed index, all finite iterates and the points \(Z_i\)
are real analytic on each of the two connected regions
\(n\cdot v<0,\ \pm v_y>0\). Consecutive \(Z_i\)'s are distinct. Indeed the equality
\(T=C(1-D)/A+CD/h\) in \eqref{eq:auxchord} uses only
\(I_y=0,\ p_i\ne0,\ h>0\) and implies \(T>0\). The strict upper
bound in that display is unnecessary here. Thus the unit-chord reflection law is analytic
on each of these domains. It holds on the nonempty open part
\(C<h<B\) by Proposition~\ref{prop:aux}, hence everywhere on each
domain. The auxiliary ellipse has squared axes \(A,h\) and
caustic parameter \(C\).

For \(h\ne C\) this is a regular planar level. As in
Section~\ref{sec:planar}, its compact circles carry translations
after a power of the map. This also applies for \(h<C\), by
\eqref{eq:H} with the short squared axis replaced by \(h\).
There are even \(j\to\infty\) with
\((Z_{j-1},Z_j)\to(Z_{-1},Z_0)\).
We must check that this projected return forces an actual return
of the spatial impact. The even parity gives
\[
 (d_j,e_j)/p_j,\ (d_{j-1},e_{j-1})/p_{j-1}
       \longrightarrow (d_0,e_0)/p_0 .
\]
Thus the quantity \(D\) in the proof of Proposition~\ref{prop:aux}
tends to zero. Its identity \(M p_{j-1}p_j D=y_j^2h/(AC)\)
gives \(y_j/p_j\to0\). Indeed \(M\) is bounded and bounded away
from zero, and the reflection formula there bounds the ratios of
successive \(|p_i|\) in both directions, since
\(|d_i|,|e_i|\le|p_i|\) and reflection is an involution.
Now \(x_jd_j-Rp_j=y_jv_{j,x}\) and \(z_jd_j-Se_j=y_jv_{j,z}\).
Dividing by \(p_j\), with \(d_0/p_0\ne0\), gives \(q_j\to q_0\).
No open aperture at \(q_0\) can capture this ray.

For \(h=C\), the auxiliary initial chord is vertical through a
focus of the ellipse with squared axes \(A,C\). Put
\(\tau=(\sqrt A-\sqrt{A-C})/(\sqrt A+\sqrt{A-C})\).
The half-angle recurrence of Corollary~\ref{cor:fold} gives
\[
 |(Z_j)_2|=\frac{2\sqrt C\,\tau^{j+1/2}}{1+\tau^{2j+1}},
 \qquad j\ge0 .
\]
Indeed after reflecting the axes to put \(Z_0\) in the first
quadrant, the initial half-angle tangent is \(\sqrt\tau\).
The next chord goes through the left focus and the absolute tangents
alternate between \(\tau^{j+1/2}\) and \(\tau^{-j-1/2}\).
The displayed heights decrease strictly, ruling out \(q_j=q_0\)
at any positive index by the entry formula.

This exclusion is uniform at large indices. Otherwise take directions
on the circle with \(v_y\ne0\) and \(j\to\infty\) for which
\(q_j\to q_0\). The lines of the outgoing chords meet \(y=0\) at
\((Rp_j/d_j,0,Se_j/d_j)\) for large \(j\).
The preceding formula forces these points to approach, along a
subsequence, \((\pm R,0,0)\). The limiting line joins this point
to \(q_0\), hence has nonzero \(z\)-velocity. But its integral
\(I_z=v_z^2(1-R^2/(A-C))\) at that point is positive, whereas
\(h=C\) requires \(I_z=0\).

Finally, the planar directions \(v_y=0\) lie on regular levels of
the original ellipse unless \(h=C\), so return when \(h\ne C\).
The two planar directions with \(h=C\) follow focal paths tending
to the long diameter. They cannot hit \(q_0\) again. Odd steps
reverse the sign of \(z\) and even steps rescale the half-angle
tangent by a nonunit positive factor. This covers the entire circle.
The uniform tail separation just proved and compactness of the circle
for the finitely many earlier impacts give a common positive distance
from \(q_0\). This proves \eqref{eq:circle} and the remaining
direction bound.
\end{proof}

\section{The original experiment and a second table}\label{sec:example}
Return to \(A=25,\ B=9,\ C=4\). The possible exponents range from
zero to \(\log 9\), with both endpoints excluded. The two marked
values in Figure~\ref{fig:rate} illustrate different ways of
computing the same function.

\par\medskip\noindent
\begin{minipage}{\linewidth}
\centering\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round]
\begin{scope}[x=.642cm,y=.642cm,shift={(0,0)}]
\draw[hair] (-5.12,0)--(5.15,0) node[right,ink] {\(x\)};
\draw[hair] (0,-2.1)--(0,2.15) node[above,ink] {\(z\)};
\draw[slate,semithick] (0,0) ellipse[x radius=5,y radius=2];
\draw[sea,line width=1.05pt] (4.498677,0.872872) --
(-4.498677,-0.872872) --
(-4.498677,0.872872) --
(4.498677,-0.872872) --
(4.498677,0.872872);
\fill[sea] (4.498677,0.872872) circle[radius=1.5pt] node[above right,ink] {\(q_0\)};
\fill[sea] (-4.498677,-0.872872) circle[radius=1.5pt] node[below left,ink] {\(q_1\)};
\fill[sea] (-4.498677,0.872872) circle[radius=1.5pt] node[above left,ink] {\(q_2\)};
\fill[sea] (4.498677,-0.872872) circle[radius=1.5pt] node[below right,ink] {\(q_3\)};
\end{scope}
\begin{scope}[shift={(4.87cm,-1.55cm)},x=6.21cm,y=1.48cm]
\draw[slate,thin] (0,2.30)--(0,0)--(1.03,0);
\foreach \x in {0,.25,.5,.75,1} \draw[slate] (\x,0)--(\x,-.042) node[below,inner sep=2pt] {\(\x\)};
\foreach \y in {1,2} {\draw[hair] (0,\y)--(1,\y); \node[left,slate] at (0,\y) {\(\y\)};}
\node[ink,anchor=west] at (.1,2.23) {\(\lambda\) per impact};
\node[ink] at (.88,.58) {\(\left|v_z^0\right|\)};
\draw[sea,line width=1pt] (0.000000,2.197225) --
(0.000000,2.029505) --
(0.000000,2.026169) --
(0.000000,2.022698) --
(0.000000,2.019082) --
(0.000000,2.015314) --
(0.000000,2.011383) --
(0.000000,2.007278) --
(0.000000,2.002988) --
(0.000000,1.998500) --
(0.000000,1.993799) --
(0.000000,1.988870) --
(0.000000,1.983697) --
(0.000000,1.978260) --
(0.000000,1.972539) --
(0.000000,1.966512) --
(0.000000,1.960151) --
(0.000000,1.953431) --
(0.000000,1.946318) --
(0.000001,1.938777) --
(0.000001,1.930770) --
(0.000002,1.922250) --
(0.000003,1.913167) --
(0.000005,1.903464) --
(0.000008,1.893075) --
(0.000013,1.881923) --
(0.000021,1.869923) --
(0.000034,1.856973) --
(0.000056,1.842957) --
(0.000091,1.827736) --
(0.000149,1.811148) --
(0.000243,1.793001) --
(0.000397,1.773064) --
(0.000647,1.751058) --
(0.001057,1.726643) --
(0.001725,1.699402) --
(0.002816,1.668814) --
(0.004597,1.634221) --
(0.007505,1.594781) --
(0.012251,1.549402) --
(0.020000,1.496633) --
(0.029697,1.447374) --
(0.039394,1.407704) --
(0.049091,1.373786) --
(0.058788,1.343762) --
(0.068485,1.316576) --
(0.078182,1.291564) --
(0.087879,1.268280) --
(0.097576,1.246406) --
(0.107273,1.225709) --
(0.116970,1.206013) --
(0.126667,1.187177) --
(0.136364,1.169092) --
(0.146061,1.151668) --
(0.155758,1.134832) --
(0.165455,1.118522) --
(0.175152,1.102686) --
(0.184848,1.087280) --
(0.194545,1.072265) --
(0.204242,1.057609) --
(0.213939,1.043282) --
(0.223636,1.029259) --
(0.233333,1.015518) --
(0.243030,1.002038) --
(0.252727,0.988802) --
(0.262424,0.975792) --
(0.272121,0.962995) --
(0.281818,0.950397) --
(0.291515,0.937986) --
(0.301212,0.925751) --
(0.310909,0.913681) --
(0.320606,0.901767) --
(0.330303,0.890000) --
(0.340000,0.878372) --
(0.349697,0.866876) --
(0.359394,0.855504) --
(0.369091,0.844250) --
(0.378788,0.833107) --
(0.388485,0.822069) --
(0.390360,0.819946) --
(0.398182,0.811131) --
(0.407879,0.800288) --
(0.417576,0.789533) --
(0.427273,0.778863) --
(0.436970,0.768272) --
(0.446667,0.757757) --
(0.456364,0.747312) --
(0.466061,0.736933) --
(0.475758,0.726617) --
(0.485455,0.716358) --
(0.495152,0.706154) --
(0.504848,0.696000) --
(0.514545,0.685893) --
(0.524242,0.675828) --
(0.533939,0.665802) --
(0.543636,0.655811) --
(0.553333,0.645851) --
(0.563030,0.635919) --
(0.572727,0.626011) --
(0.582424,0.616123) --
(0.592121,0.606250) --
(0.601818,0.596390) --
(0.611515,0.586538) --
(0.621212,0.576690) --
(0.630909,0.566841) --
(0.640606,0.556988) --
(0.650303,0.547125) --
(0.660000,0.537249) --
(0.669697,0.527353) --
(0.679394,0.517434) --
(0.689091,0.507485) --
(0.698788,0.497500) --
(0.708485,0.487475) --
(0.718182,0.477401) --
(0.727879,0.467273) --
(0.737576,0.457082) --
(0.747273,0.446822) --
(0.756970,0.436482) --
(0.766667,0.426054) --
(0.776364,0.415527) --
(0.786061,0.404891) --
(0.795758,0.394131) --
(0.801784,0.387377) --
(0.805455,0.383235) --
(0.815152,0.372187) --
(0.824848,0.360969) --
(0.834545,0.349561) --
(0.844242,0.337940) --
(0.853939,0.326080) --
(0.863636,0.313949) --
(0.873333,0.301512) --
(0.883030,0.288724) --
(0.892727,0.275534) --
(0.902424,0.261875) --
(0.912121,0.247668) --
(0.921818,0.232806) --
(0.931515,0.217150) --
(0.941212,0.200512) --
(0.950909,0.182616) --
(0.960606,0.163044) --
(0.970303,0.141093) --
(0.980000,0.115408) --
(0.989480,0.083434) --
(0.994466,0.060411) --
(0.997089,0.043776) --
(0.998469,0.031735) --
(0.999195,0.023010) --
(0.999576,0.016687) --
(0.999777,0.012102) --
(0.999883,0.008777) --
(0.999938,0.006365) --
(0.999968,0.004616) --
(0.999983,0.003348) --
(0.999991,0.002428) --
(0.999995,0.001761) --
(0.999998,0.001277) --
(0.999999,0.000926) --
(0.999999,0.000672) --
(1.000000,0.000487) --
(1.000000,0.000353) --
(1.000000,0.000256) --
(1.000000,0.000000);
\draw[sea,fill=white] (0,2.197225) circle[radius=1.65pt];
\draw[sea,fill=white] (1,0) circle[radius=1.65pt];
\draw[slate,densely dotted] (0.390360,0.000000)--(0.390360,0.819946);
\fill[rust] (0.390360,0.819946) circle[radius=1.65pt];
\draw[slate,densely dotted] (0.801784,0.000000)--(0.801784,0.387377);
\fill[rust] (0.801784,0.387377) circle[radius=1.65pt];
\draw[rust,thin] (.39036,.81995)--(.49,1.23) node[above right,inner sep=0pt] {4-periodic limit};
\node[below left,ink,inner sep=2pt] at (.793,.367) {sample};
\end{scope}
\end{tikzpicture}
\par\smallskip
\refstepcounter{figure}\label{fig:rate}
\small\raggedright\textbf{\color{sea}Figure \thefigure.}\enspace Left, the four-periodic planar polygon
of Section~\ref{sec:four}. Right, the rate from \eqref{eq:double}
as a function of the absolute short-axis velocity. The marked
abscissae are \(4/\sqrt{105}\) and \(3/\sqrt{14}\).
\end{minipage}\par\medskip

\noindent\textbf{A periodic limit.}
At \(h_4=100/21\), the four edge lengths have product \(256\).
Equations \eqref{eq:hess} and \eqref{eq:hill} give
\[
 2+256\det\mathcal B=\frac{76986802}{2893401},\qquad
 \lambda(h_4)=\operatorname{arcosh}\left(\frac{25}{9}\sqrt{\frac{5}{21}}\right)
 =0.819946471964\ldots .
\]
The integral \eqref{eq:double} gives the same rate.
For a direct spatial test, launch along \((5,8,4)/\sqrt{105}\).
By Corollary~\ref{cor:ratio} the ratio \(R_{j+4}/R_j\) should tend
to \(0.03763631433635924\ldots\). Directly iterating the spatial
reflection law gives
\[
\begin{array}{rccc}
j & 4 & 12 & 20 \\
\hline
R_{j+4}/R_j &0.037707405858408 &0.037636314479049 &0.037636314336360
\end{array}
\]
The last few digits are sensitive to roundoff at large indices, as
the orbit approaches the invariant plane.

\smallskip
\noindent\textbf{A reproducible launch from the experimental family.}
For \(v^0=(1,2,3)/\sqrt{14}\), \(h=101/14\) and
\[
 K\simeq 0.0879709265413,\quad
 \Delta\simeq0.0648205773740,\quad
 \lambda\simeq0.387377042755 .
\]
The original program sampled directions randomly \cite{mountain}.
Here, at the fifteenth impact \(z\) is close to its greatest
possible value in magnitude. The fluctuation in the last column
illustrates the bounded error in \(-\log R_j-j\lambda\).

\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(j\)&\(y_j\)&\(z_j\)&\(R_j\)&\(-\log(R_j)/j\)\\
\midrule
  3& \( 3.22456\cdot10^{-2}\)& \( 1.015062\)&\(1.54159\cdot10^{-1}\)&0.623258\\
  4& \(-4.30230\cdot10^{-1}\)& \(-1.150005\)&\(2.30636\cdot10^{-1}\)&0.366729\\
 15& \(-7.20225\cdot10^{-3}\)& \( 1.968631\)&\(2.76583\cdot10^{-3}\)&0.392694\\
 30& \(-2.54854\cdot10^{-5}\)& \(-1.928876\)&\(8.60784\cdot10^{-6}\)&0.388761\\
 60& \(-1.73767\cdot10^{-10}\)& \(-1.189819\)&\(8.88388\cdot10^{-11}\)&0.385737\\
120& \( 7.47288\cdot10^{-22}\)& \(-1.022150\)&\(3.26845\cdot10^{-21}\)&0.393083\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Two tables with the same rate.}
Figure~\ref{fig:gap} shows the ambiguity if the table is unknown.
Keep \(A=25,\ C=4,\ h=h_4\). In this case \(p_2(\xi)\) is invariant
under \(\xi\mapsto1/4-\xi\). Thus \(B=9\) and \(B'=36/5\) give
the same rate, since \(1/4-1/9=5/36\). For the second table choose
the launch through its own focal vertex in direction
\((0,4,\sqrt5)/\sqrt{21}\). Its squared short-axis component is
\(5/21\), compared with \(16/105\) for the first launch.
Recovering the absolute short-axis component therefore requires
knowing the table.

\smallskip
\noindent\textbf{Checks at the singularity.}
For comparison with an exact zero of one height, take an impact at
\[
 q=\left(\sqrt{\frac{A(A-B)}{A-C}},0,\sqrt{\frac{C(B-C)}{A-C}}\right),
 \qquad v=(0,1,-3)/\sqrt{10}.
\]
Then \(q\in E\cap\HH\), \(h=75/14\), and
\(W=0.155089002383\ldots\) from \eqref{eq:cross}. Evaluating the regular
primitives at the neighboring impacts checks the increment on both
sides. For numerical integration, \(t=C-s^2\) removes the radial
square root. On \((h,A)\), put \(t=h+(A-h)\sin^2\theta\). With
\(r_\theta=\sqrt{t-C}\) and \(b=\sqrt{B-C}\), the principal value
in \eqref{eq:K} can be evaluated without a pole,
\[
 K=\frac{\displaystyle\int_0^{\pi/2}
 \frac{\dd\theta}{b\,r_\theta(r_\theta+b)}}
 {\displaystyle\int_0^{\pi/2}\frac{\dd\theta}{r_\theta}} .
\]
Indeed the principal value of \(\int_0^{\pi/2}\dd\theta/(B-t)\)
is zero by putting \(u=\tan\theta\). Subtract \(1/b\) from
\(1/r_\theta\) in the numerator before cancelling \(B-t\).

At 120 decimal digits of working precision we checked the first
eleven increments after \(q_1\) for the sample launch and after
the first impact for its reverse, four each for the normalized
directions \((1,2,1)\) and \((-2,1,5)\), and the two adjoining
increments at the umbilic. The largest absolute residual was below
\(10^{-82}\).
The four-periodic rate was checked using quadrature, a differentiated
perimeter and the matrix product. Additional checks used
\eqref{eq:gap} at six levels, the open Hessian minors for four arc lengths,
and half-period traces at periods four, six and ten. These are finite
checks. The estimates above follow from the proofs.

\smallskip
\noindent\textbf{An independent real-variable check of the rate.}
Fix \(A,C,h\) and denote the rate as a function of \(B\) by \(\Lambda(B)\).
Let \(c_* = M^{-1}\int_{-\infty}^0 \dd t/G(t)\).
By \eqref{eq:double},
\[
 \Lambda(B)=\int_{-\infty}^C(c_*-\mathbf 1_{t<0})F(B,t)\dd t,
 \qquad F(B,t)=\frac{\gb}{(B-t)G(t)} .
\]
Expanding the cubic \(G^2\) gives
\[
 \partial_B(\gb\,\partial_B F)
 =\partial_t\left(\frac{G(t)}{(B-t)^2}\right)-\frac{1}{2G(t)} .
\]
On compact \(B\)-intervals in \((h,A)\), all needed \(B\)-derivatives
are dominated by a constant times \(1/G(t)\). The last term cancels
under the weight. The primitive in the first term vanishes at both
endpoints, leaving the jump at zero. Thus
\[
 (\gb\Lambda')'=-G(0)/B^2,\qquad
 \gb\Lambda'=G(0)(1/B-d_*)
\]
for a constant \(d_*\). Since
\(\gb=G(0)B^2\sqrt{\mathcal D_h(1/B)}\), this gives
\[
 \frac{\mathrm d}{\mathrm ds}\Lambda(1/s)
       =\frac{d_*-s}{\sqrt{\mathcal D_h(s)}}.
\]
The integral for \(\Lambda\) tends to zero at \(B=h,A\), since
\(\gb\to0\) and \(B-t\ge h-C\). These two boundary values force
\(d_*=d\) in Section~\ref{sec:gap}. Integration recovers
\eqref{eq:gap} at \(s=1/B\), independently of Green function symmetry.

\subsection{A return to the entry point despite transverse decay}
Take the positive-\(x\), positive-\(z\) umbilic \(q_0\) for squared axes
\((A,B,C)=(25,9,4)\). By Theorem~\ref{th:dimension} a sufficiently small opening there
captures the directions with \(n\cdot v=-2/3\). To compare two rays
with the same tangential bearing, put
\[
 t_0=(-n_z,0,n_x),\qquad
 v(h)=-\sqrt{h/B}\,n+\sqrt{1-h/B}\,(4e_y+3t_0)/5,
\]
where \(n=n(q_0)\) and \(e_y=(0,1,0)\).
At \(h=C\) this gives a captured ray. At \(h=h_4=100/21\)
the closed-table path flattens exponentially, yet it returns to the
opening at its fourth impact.

\par\medskip\noindent
\begin{minipage}{\linewidth}
\centering\begin{tikzpicture}[font=\footnotesize, line join=round,line cap=round]
\begin{scope}[x=.48cm,y=.48cm]
\draw[hair] (-5.35,0)--(5.35,0) (0,-2.6)--(0,2.6);
\draw[ink,semithick] (0,0) ellipse [x radius=5,y radius=2.182179];
\draw[sea,dashed] (0,0) ellipse [x radius=4.582576,y radius=.872872];
\draw[rust,thick] (4.582576,-.872872) rectangle (-4.582576,.872872);
\draw[rust,thick,->] (4.582576,-.8)--(4.582576,.38);
\draw[rust,thick,->] (2,.872872)--(.7,.872872);
\draw[rust,thick,->] (-4.582576,.8)--(-4.582576,-.38);
\draw[rust,thick,->] (-2,-.872872)--(-.7,-.872872);
\foreach \x in {-4.582576,4.582576} \foreach \y in {-.872872,.872872}
  \fill[rust] (\x,\y) circle[radius=1.45pt];
\node[ink,above] at (4.8,1.02) {\(Z_0\)};
\node[ink,below] at (4.8,-1.02) {\(Z_{-1}\)};
\node[ink,above] at (-4.8,1.02) {\(Z_1\)};
\node[ink,below] at (-4.8,-1.02) {\(Z_2\)};
\node[slate] at (0,-3.25) {Auxiliary ellipse at \(h_4\)};
\end{scope}
\begin{scope}[shift={(3.72cm,-1.00cm)},x=.585cm,y=.244cm]
\foreach \y in {0,5,10} {
  \draw[hair] (0,\y)--(12,\y);
  \node[left,slate] at (0,\y) {\(\y\)};
}
\foreach \x in {0,2,4,6,8,10,12} \node[below,slate] at (\x,-.18) {\(\x\)};
\node[above right,ink] at (-.2,10.5) {\(\|q_j-q_0\|\)};
\node[right,slate] at (12.05,0) {\(j\)};
\draw[sea,thick] (4.0,11.35)--(4.85,11.35);
\fill[sea] (4.425,11.35) circle[radius=1.55pt];
\node[right,ink] at (4.85,11.35) {\(h=C\)};
\draw[rust,semithick,dashed] (8.55,11.35)--(9.45,11.35);
\draw[rust,fill=white,thick] (9,11.35) circle[radius=1.55pt];
\node[right,ink] at (9.45,11.35) {\(h=h_4\)};
\draw[sea,semithick] (0,0.00000000)--(1,4.87951807)--(2,9.34005817)--(3,1.16682546)--(4,9.41505513)--(5,1.16465748)--(6,9.41507184)--(7,1.16465530)--(8,9.41507186)--(9,1.16465529)--(10,9.41507186)--(11,1.16465529)--(12,9.41507186);
\draw[thick,sea,fill=sea] (0,0.00000000) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (1,4.87951807) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (2,9.34005817) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (3,1.16682546) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (4,9.41505513) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (5,1.16465748) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (6,9.41507184) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (7,1.16465530) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (8,9.41507186) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (9,1.16465529) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (10,9.41507186) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (11,1.16465529) circle[radius=1.45pt];
\draw[thick,sea,fill=sea] (12,9.41507186) circle[radius=1.45pt];
\draw[rust,semithick,dashed] (0,0.00000000)--(1,4.99097655)--(2,8.72871561)--(3,8.92909043)--(4,0.00000000)--(5,1.78088517)--(6,8.72871561)--(7,9.13779172)--(8,0.00000000)--(9,1.77280957)--(10,8.72871561)--(11,9.13809597)--(12,0.00000000);
\draw[thick,rust,fill=white] (0,0.00000000) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (1,4.99097655) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (2,8.72871561) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (3,8.92909043) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (4,0.00000000) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (5,1.78088517) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (6,8.72871561) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (7,9.13779172) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (8,0.00000000) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (9,1.77280957) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (10,8.72871561) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (11,9.13809597) circle[radius=1.45pt];
\draw[thick,rust,fill=white] (12,0.00000000) circle[radius=1.45pt];
\end{scope}
\end{tikzpicture}
\par\smallskip
\refstepcounter{figure}\label{fig:entry}
\small\raggedright\textbf{\color{sea}Figure \thefigure.}\enspace Left, the rectangular orbit of
Appendix~\ref{app:fed} and its elliptic caustic. Right, distances
from the entry measured in the closed spatial table. The filled
dots correspond to the captured direction. The open dots at
\(4,8,12\) are exact returns of the position.
\end{minipage}\par\medskip

To see the return directly, take any \(A>2C\) with \(h_4<B\).
In the auxiliary ellipse the initial vertical chord has endpoints
\[
 Z_{-1},Z_0=\left(\sqrt{A-C},\,\mp C/\sqrt{A-C}\right).
\]
At \(Z_0\) both components of the normal equal \(\sqrt{A-C}/A\).
The outgoing chord is horizontal, so symmetry closes the rectangle.
The even return of the two auxiliary points gives \(D=0\) in the
notation of Appendix~\ref{app:fed}, hence \(y_4=0\). The two line
ratios in the proof of Theorem~\ref{th:dimension} give \(q_4=q_0\).
Repeating gives \(q_{4k}=q_0\) for all \(k\ge1\). Only the
position repeats. The coordinate \(W\) strictly increases, ruling
out a return of the spatial state.

\clearpage
\appendix
\numberwithin{equation}{section}
\section{The two degenerations and a planar construction}\label{app:fed}

\noindent\textbf{The Abelian coordinate.}
Use \((X_1,X_2,X_3)=(z,y,x)\) in Fedorov \cite{fed}.
In his Eq.~(5.5) take the caustic parameters \(h,B\), so
\(R_5(t)=(t-B)^2G(t)^2\). On a regular flight segment set
\[
 \mathfrak w_t=\tfrac12\dot t\!\!\prod_{s\in\{r,u,w\},\,s\ne t}(t-s),
 \qquad t=r,u,w .
\]
Equation~\eqref{eq:speed} gives \(\mathfrak w_t^2=R_5(t)\).
The first two constant Abelian sums in (5.5) then give
\[
 \sum_t \frac{[1+K(t-B)]\dd t}{\mathfrak w_t}=0 .
\]
Indeed, the sums with numerators \(1,t\) vanish by partial fractions,
so this specialization needs no limit of a theta quotient. The
three values of \(\mathfrak w_t/(t-B)\) are
\(-\sigma_r G(r),\sigma_u G(u),\sigma_w G(w)\), respectively.
Thus the displayed relation is \(\dd W=\sigma_r g(r)\dd r\).
It gives the local translation. Lemma~\ref{lem:cross} matches the
finite parts when two roots meet, and Theorem~\ref{th:sharp} relates
this coordinate to a measurement through those crossings.
For the root-function framework see \cite[Eqs.~(3.18), (3.23)]{fed}.
The logarithmic angle in \cite[Lemma~4.3]{fed} concerns a surface
geodesic at an umbilic.

\smallskip
\noindent\textbf{The endpoint.}
Fedorov's Eqs.~(6.7)--(6.13) use \(h=C\).
With \(\chi\) from Section~\ref{sec:endpoint}, his shift is
\(4S_{23}=2\log\chi\). For finite real phases the two phase variables
in (6.12) tend together to the same signed infinity at each end.
The dominant term of the two-variable denominator has size
\(\asymp\exp((|z_{1n}|+|z_{2n}|)/2)\), while the numerator of
\(X_2\) has size \(\asymp\exp(|z_{1n}|/2)\).
Thus the middle-coordinate rate is \(-2S_{23}=-\log\chi\).
Equation~\eqref{eq:ends} obtains it as a limit from \(h>C\).

\smallskip
\noindent\textbf{The focal hyperbola.}
Put \(R=\sqrt{A-B},\ S=\sqrt{B-C}\). For each oriented spatial
chord \(i\), form the quantities
\[
 d_i=v_y,\qquad p_i=(xv_y-yv_x)/R,\qquad e_i=(zv_y-yv_z)/S .
\]
They are constant along the line. Since \(I_y=0\), \(p_i^2=d_i^2+e_i^2\).
Here \(p_i\ne0\), since otherwise \(v_y=y=0\).
In fact \(|p_i|\asymp \rho_i\), by the definition and
\(yv=(xd_i-Rp_i,yd_i,zd_i-Se_i)\).
Thus the scale of this triple records the decay. Its direction gives
another planar orbit.

\begin{proposition}\label{prop:aux}
For every orbit in \(\Sg\) the points
\begin{equation}\label{eq:aux}
 Z_i=\left(\sqrt A\,d_i/p_i,\ (-1)^i\sqrt h\,e_i/p_i\right)
\end{equation}
are consecutive impacts in the ellipse of squared semiaxes \(A,h\),
with elliptic caustic of parameter \(C\).
\end{proposition}

If the line meets \(y=0\) at \((\widehat x,0,\widehat z)\), its
ratios are \(d_i/p_i=R/\widehat x\) and
\(e_i/p_i=R\widehat z/(S\widehat x)\).
Formally at \(h=C\) the formula becomes Fedorov's (6.15) up to an index
shift and a reflection. The ratios also work when \(d_i=0\).

\clearpage
\begin{proof}
Use unprimed and primed triples for the incident and reflected
chords at \(q=(x,y,z)\). Put
\[
 a=Rx/A,\qquad b=Sz/C,\qquad
 M=1-a^2+b^2=B|N|^2,\qquad L=d-ap-be=yN\cdot v .
\]
Specular reflection gives
\[
 (d',p',e')=(d,p,e)-2L(1,a,-b)/M .
\]
Write \((d,e)=p(\cos\theta,\sin\theta)\) and similarly for the
primed triple. Define
\[
 D=\sin^2((\theta-\theta')/2),\quad T=\sin^2((\theta+\theta')/2),
 \qquad \Pi=Mpp'.
\]
Expansion using \(p^2=d^2+e^2\) gives
\[
\begin{gathered}
 \Pi D=L^2,\quad \Pi(1-D)=(e+bd)^2,\quad
 \Pi T=(p-ad)^2,\quad \Pi(1-T)=(bp+ae)^2,\\
 \Pi\sin(\theta+\theta')=2(p-ad)(bp+ae).
\end{gathered}
\]
Since \(|a|<1\), \(p-ad\ne0\), hence \(\Pi>0\).
Squaring the formula for \(yv\) and using \(q\in E\) gives
\(A(p-ad)^2-C(e+bd)^2=y^2\).
Also \(L^2=y^2 h/(AC)\). Thus
\begin{equation}\label{eq:auxchord}
 T=\frac CA(1-D)+\frac Ch D,\qquad 0<T<1.
\end{equation}
The alternating signs in \eqref{eq:aux} make \(T\) the squared
sine of the half-difference of the two actual ellipse parameters,
and \(D\) that of their half-sum. For the auxiliary chord with
unit direction \(m\) and initial point \(Z\), direct substitution gives
\[
 Ah\left(m\cdot\operatorname{diag}(1/A,1/h)Z\right)^2
   =\frac{AhT}{h+(A-h)D}=C .
\]
This is the planar caustic parameter by \eqref{eq:disc}.

It remains to exclude reversal along the incoming line.
We have \(b\ne0\) by Lemma~\ref{lem:radial} and
\((bp+ae)^2\ge(1-C/A)(e+bd)^2\) by \eqref{eq:auxchord}.
If \(bp+ae\) failed to have the sign of \(bp\), then
\[
 |bp+ae|=|a||e|-|b||p|<\sqrt{1-C/A}\,|e+bd|,
\]
since \(|a|<\sqrt{1-C/A}\) and \(|p|\ge|d|\).
Thus \(\sin(\theta+\theta')\) has the sign of \(z\).
As \(z\) alternates, the determinants \(\det(Z_i,Z_{i+1})\)
have constant nonzero sign. Reversal is impossible.
At each vertex the incident line is one of two tangents to the
strictly interior caustic. Reflection preserves the parameter and
exchanges the tangents, since a normal chord would have parameter
at least \(h\). This proves the reflection law.
\end{proof}

In fact, keeping the scale \(\sqrt C\) of (6.15) for \(h>C\)
would give the chord parameter
\[
 C\,\frac{(1-D)/A+D/h}{(1-D)/A+D/C},
\]
which decreases strictly with \(D\).
The limiting ellipse has squared semiaxes \(A,C\) and caustic
parameter \(h\). These two sets of planar data are paired in
Stachel's Theorem~1 \cite{stachel}. Formula~\eqref{eq:aux} starts
from the spatial lines and makes no assertion of length equality
with the spatial orbit.

\clearpage
\section{Recovering the rate from nearby regular caustics}\label{app:freq}

Casas and Ram\'irez-Ros \cite[Appendix A.6, Eqs.~(26)--(28)]{cr}
proved an inverse-logarithmic expansion at a simple singular collapse.
We compute the splitting coefficient in terms of the two heights and
retain the finite parts of the two logarithms. This gives a way to
remove the leading finite-window error.

Fix \(A,B,C,h\) as in \eqref{eq:sector}. Take regular caustics \(h,B\pm\epsilon\),
where \(\epsilon>0\) is small. Order \(B,B\pm\epsilon\) as
\(b_-<b_+\). Put
\[
 L=\log((A-C)/\epsilon),\qquad
 U=\int_h^B\frac{\dd t}{G(t)},\quad V=\int_B^A\frac{\dd t}{G(t)},
 \quad \rho_*=\frac1{2(U+V)}\int_0^C\frac{\dd t}{G(t)} .
\]
In the convention of \cite[Eq.~(21)]{cr}, let \(J_j[P]\) denote
integration of \(P(t)/\sqrt{G(t)^2(t-b_-)(t-b_+)}\) with the positive
square root over \([0,C],[h,b_-],[b_+,A]\), respectively, for
\(j=0,1,2\). The frequencies solve
\[
 J_0[P]-2\omega_1 J_1[P]+2\omega_2 J_2[P]=0,\qquad P=1,\ B-t.
\]

\begin{proposition}[Splitting of the frequencies]\label{prop:freq}
Approaching \(B\) from either side gives
\begin{equation}\label{eq:freq}
 \lim_{L\to\infty}L\big((\omega_1,\omega_2)-(\rho_*,\rho_*)\big)
     =\frac{\lambda(h)}{2(U+V)}(V,-U).
\end{equation}
More precisely, write \(s_L=\omega_1-\omega_2\). Then
\begin{equation}\label{eq:offset}
 s_L=\frac{\lambda(h)}{2(L+\sigma)}+O(e^{-L}),\qquad
 \frac{2L}{s_{2L}^{-1}-s_L^{-1}}
      =\lambda(h)+O(Le^{-L}).
\end{equation}
The offset \(\sigma\) below is the same on both sides.
\end{proposition}
\begin{proof}
Put \(l_-=B-h,\ l_+=A-B\), and define
\[
 c_\pm=\log\frac{4l_\pm}{A-C}
     +\int_0^{l_\pm}\left(\frac{G_B}{G(B\pm x)}-1\right)\frac{\dd x}x,
 \qquad
 \sigma=\frac{V c_-+U c_+}{U+V}.
\]
The integrals converge since the difference in parentheses is \(O(x)\)
at zero and the other endpoint has an integrable square-root singularity.
For \(j_i=J_i[1]\), the required estimates are
\begin{align*}
 G_B j_1 &=L+c_-+O(\epsilon L),&
 G_B j_2 &=L+c_++O(\epsilon L),\\
 J_1[B-t]&=U+O(\epsilon L),&
 J_2[B-t]&=-V+O(\epsilon L).
\end{align*}
To see the first line, use \(x=|t-B|\). The kernel on each side is
either \(\dd x/\sqrt{x(x+\epsilon)}\) starting at \(0\) or
\(\dd x/\sqrt{x(x-\epsilon)}\) starting at \(\epsilon\). The integral
of the constant term \(1\) up to \(l=l_\pm\) is respectively
\(2\operatorname{arsinh}\sqrt{l/\epsilon}\) or
\(2\operatorname{arcosh}\sqrt{l/\epsilon}\). Both equal
\(\log(4l/\epsilon)+O(\epsilon)\). For the subtracted integrand the
region \(x\le2\epsilon\) costs \(O(\epsilon)\), including any omitted
part. For \(x\ge2\epsilon\) the kernel differs from \(1/x\) by
\(O(\epsilon/x^2)\). Multiplication by the difference vanishing
at zero and integration give \(O(\epsilon L)\). The same estimates
with a factor \(\pm x\) give the second line. Both \(J_0\) integrals
differ from their limits by \(O(\epsilon)\).

By \eqref{eq:K}, \(c_--c_+=G_B K(U+V)\). Dividing the first
frequency equation by \(L\) gives a nonsingular limiting system
together with the second equation. Hence the frequencies are bounded
and converge to \(\rho_*\). The second equation gives the \emph{same}
remainder \(r_L=O(\epsilon L)\) in both components,
\[
 (\omega_1,\omega_2)=(\rho_*+r_L)(1,1)+\frac{s_L}{U+V}(V,-U).
\]
In the first equation this remainder multiplies \(j_1-j_2=O(1)\).
Consequently
\[
 2s_L(L+\sigma)
   =G_B\left(\int_0^C\frac{f(t)}{G(t)}\dd t
                       -2\rho_* K(U+V)\right)+O(\epsilon L)
   =\lambda(h)+O(\epsilon L)
\]
by \eqref{eq:rate}. This proves \eqref{eq:freq} and the first part
of \eqref{eq:offset}. Taking reciprocals gives
\(s_L^{-1}=2(L+\sigma)/\lambda(h)+O(L^2 e^{-L})\).
Subtracting at \(2L,L\) cancels the offset and proves the second part.
\end{proof}

\noindent\textbf{Size of the correction.}
For \(A=25,\ B=9,\ C=4,\ h=100/21\) the exact value from
\eqref{eq:four} is \(0.819946471964\ldots\).
Using caustics \(h,B-\epsilon\), separate quadratures give
\[
\begin{array}{c@{\qquad}ccc}
 \toprule
 L & 2L s_L & 2(L+\sigma)s_L & 2L/(s_{2L}^{-1}-s_L^{-1})\\
 \midrule
16 & 0.760892620642 & 0.819946500583 & 0.819946441126\\
32 & 0.789316523691 & 0.819946471965 & 0.819946471965\\
 \bottomrule
\end{array}
\]
Here \(L\) counts logarithmic scales of caustic separation.
The improvement assumes exact frequency data. Taking a reciprocal
amplifies observational errors for small \(s_L\).

\section*{Verification and scope}
The proofs use the reflection equations and the cited classical
results. The numerical checks use independent integrations of the
two-interval Green function and of the regular frequency equations.
For the entry calculation, direct three-dimensional reflection was
compared with a separately iterated auxiliary ellipse at 160 decimal
digits. The 144 initial states cover four umbilics on each of three
tables and levels below, at and above \(C\). The discrepancies in
the checked identities over thirteen vertices were less than
\(10^{-65}\). These finite comparisons test signs and normalizations.
They cannot establish nonreturn for infinite time.

The inverse question here concerns an exact asymptotic rate with
a known mirror. The direction circle in \eqref{eq:circle} concerns
a fixed point inside the opening. A three-dimensional family across
the opening still has zero incident flux.
{\small\section*{Origin and contributions}
Mingli Yuan posed the trapping question and published the numerical
experiment \cite{mountain} in 2023. His 2023 lecture on billiards
placed focal trapping next to the variational argument for periodic
polygons. He proposed examining the connection with the Legendre
transform and directed the present study. He also supplied Fedorov's 1999
article for comparison. OpenAI Codex developed the
mathematical derivations and proofs in this draft, surveyed related
literature, prepared the figures and numerical checks, and wrote most
of the English text.
\par}

\end{document}